\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage{booktabs,array}
\usepackage{placeins}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Log-concavity and Kesten-Stigum tightness for planted 3-SAT broadcasts},pdfauthor={Yan Ru Pei},pdfkeywords={reconstruction on trees, hypertrees, Kesten-Stigum bound, planted satisfiability, less-noisy order, chi-square capacity, robust reconstruction}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}

\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}

\newcommand{\Cchi}{C_{\chi^2}}
\newcommand{\BP}{\mathrm{BP}}
\newcommand{\BEC}{\mathrm{BEC}}
\newcommand{\BSC}{\mathrm{BSC}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\Pois}{\mathrm{Pois}}
\newcommand{\lnle}{\le_{\mathrm{ln}}}
\newcommand{\degle}{\le_{\mathrm{deg}}}

\newcommand{\dKS}{d_{\mathrm{KS}}}
\newcommand{\aKS}{\alpha_{\mathrm{KS}}}
\newcommand{\ptc}{p_{\mathrm{tc}}}

\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\title{Log-concavity and Kesten--Stigum tightness\\ for planted 3-SAT broadcasts}
\author{Yan Ru Pei\\[0.3em]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
We study tree reconstruction for planted random 3-SAT in which the planted assignment fixes the law of the
number of true literals in a clause (Barthel et al.). The plantings without a local field form a family indexed
by the probability $p_0\in[0,\frac14]$ that a clause has three true literals, from planted NAE-SAT to
planted 3-XOR-SAT. On the Poisson hypertree that describes them locally we prove that the Kesten--Stigum (KS)
bound is the reconstruction threshold for $0\le p_0\le0.0321$, with a computer-assisted step for $p_0>p_t\approx0.0283$,
and that it is not the threshold for $\ptc<p_0<\frac14$, where $\ptc=(7-3\sqrt5)/4\approx0.0729$; there reconstruction
holds at $T(p_0)<1$ times the KS density. For robust reconstruction (leaves seen through an arbitrary weak channel)
KS is the threshold for every $p_0<\frac14$. At the KS point robust reconstruction fails for $p_0<\ptc$, with
an explicit radius computer-assisted for $p_0>p_t$, and holds for $p_0>\ptc$. This is decided by the sign of
the second-order coefficient $c(p_0)=\frac23(1+8p_0)(p_0p_2/p_1^2-1)$ of the $\chi^2$-capacity recursion, where $p_j$ is
the probability of a clause pattern with $j$ false literals; $c<0$ exactly when these weights are strictly
log-concave. At second order this explains the numerical coincidence, found by Krzakala, M\'ezard and
Zdeborov\'a, of the tricritical point (where the predicted transition becomes discontinuous) with the power-law
planting. The proofs use a gauge making the signed clause channel binary memoryless symmetric, Gu's less-noisy
comparison with erasure channels, an explicit two-moment Gu--Pandey argument, and exact interval arithmetic. Finally, for
every density above $0.9919$ we show reconstruction below KS once $p_0$ is close enough to $\frac14$.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The model and the question}\label{sec:question}

In planted random 3-SAT one draws a uniform assignment $x^*\in\{\pm1\}^n$ and then $m=\lfloor\alpha n\rfloor$
clauses that $x^*$ satisfies. If the clauses are uniform among those that $x^*$ satisfies, the literal
signs at each variable are biased towards its planted value, and the planted assignment is easy to
find~\cite[\S3.4.1]{FeldmanPerkinsVempala2018}. Barthel,
Hartmann, Leone, Ricci-Tersenghi, Weigt and Zecchina~\cite{Barthel2002} proposed instead to prescribe the law
of the \emph{truth pattern} of a clause. For a clause on variables $i_1,i_2,i_3$ with literal signs
$q\in\{\pm1\}^3$, the truth pattern is $t=(q_kx^*_{i_k})_{k=1,2,3}$, so $t_k=+1$ when the $k$th literal is
true. We draw $t$ from the law
\begin{equation}\label{eq:Q}
\begin{aligned}
&Q(+++)=p_0, && Q(t)=p_1=\tfrac{1-4p_0}{6}\ \text{if $t$ has exactly one $-1$},\\
&Q(---)=0, && Q(t)=p_2=\tfrac{1+2p_0}{6}\ \text{if $t$ has exactly two $-1$},
\end{aligned}
\end{equation}
with $p_0\in[0,\frac14]$; thus $p_j$ is the weight of each pattern with exactly $j$ false literals. We call
\eqref{eq:Q} the CDC planting (for clause distribution control). Then $\E t_k=0$: no literal is biased
towards being true, so there is no local field. Lemma~\ref{lem:classification} shows that~\eqref{eq:Q} is
exactly the family of exchangeable satisfiable plantings with this property. The pair correlation and the
three-body coefficient are
\begin{equation}\label{eq:fourier}
\lambda:=\E t_kt_l=\frac{4p_0-1}{3}\in[-\tfrac13,0],\qquad \E t_1t_2t_3=4p_0 .
\end{equation}
At $p_0=0$ the planting is uniform on the six not-all-equal patterns (planted NAE-SAT), and at $p_0=\frac14$
it is uniform on the four patterns with an even number of false literals (planted 3-XOR-SAT).

Locally, such a formula looks like a Poisson hypertree. Each variable lies in a Poisson number of clauses of
mean $3\alpha$; in the tree rooted at a variable, every variable has $\Pois(d)$ child clauses with
$d:=3\alpha$, and every clause has two child variables. The planted values are broadcast down the tree:
the root value is uniform, and each clause draws its pattern $t\sim Q$ and the values of its children
independently and uniformly, which determines its literal signs. In the \emph{reconstruction problem} one
observes the tree, all literal signs and the planted values at depth $k$, and asks whether this data keeps
a non-vanishing amount of information about the root value as $k\to\infty$. Section~\ref{sec:model} gives
the precise definitions.

The Kesten--Stigum (KS) quantity of this broadcast is
\begin{equation}\label{eq:kappa}
\kappa:=2d\lambda^2=6\alpha\lambda^2,\qquad\text{so}\qquad \kappa=1\iff \alpha=\aKS(p_0):=\frac{1}{6\lambda^2}=\frac{3}{2(1-4p_0)^2}.
\end{equation}
Reconstruction is possible when $\kappa>1$ (Corollary~\ref{cor:R3}; this is the hypertree version of the
census bound of Kesten and Stigum~\cite{KestenStigum1966}, cf.~\cite[p.~2]{Gu2026}). The KS bound is
\emph{tight} at $p_0$ if reconstruction is impossible for every $\kappa\le1$. The question is for which $p_0$
this holds.

Krzakala, M\'ezard and Zdeborov\'a~\cite{KMZ2014} studied this family with the cavity method and population
dynamics. In their phase diagram~\cite[Fig.~1 and p.~12]{KMZ2014}, the local stability line of the
factorized fixed point is the KS line~\cite[eq.~(28)]{KMZ2014}, and the transition is continuous, with the
dynamical, condensation and KS densities equal, when the weight $p_1$ exceeds $0.118(3)$; below that it is
discontinuous. The value of $p_1$ at which the type of the transition changes is called the
\emph{tricritical point}. Since $p_1=(1-4p_0)/6$, this predicts that KS is tight for $p_0$ below about
$0.0725$ and not tight above. They also observed that the tricritical value agrees, within numerical
precision, with $p_1=0.1180$, the value for the power-law reweighting of~\cite[eq.~(7)]{KMZ2014} at its special
parameter $\gamma^*$ of~\cite[eq.~(17)]{KMZ2014}, which gives a clause with $j$ true literals a weight proportional
to $(\gamma^*)^j$; they wrote that they ``did not find a theoretical reason for this''~\cite[p.~12]{KMZ2014}.

Rigorously, the case $p_0=0$ is covered by Gu's theorem~\cite[Theorem~1(i)]{Gu2026}. That theorem concerns the
\emph{special} broadcast on $r$-uniform hypertrees, in which every hyperedge has a parent and $r-1$ children and
its kernel puts weight $\lambda+(1-\lambda)2^{1-r}$ on the pattern where all children agree with the parent and
$(1-\lambda)2^{1-r}$ on every other pattern~\cite[eq.~(39)]{Gu2026}; such kernels are symmetric under a global sign
flip. Gu proves KS tightness for $r=3,4$, and $p_0=0$ is the case $r=3$, $\lambda=-\frac13$. For $p_0>0$ the
clause kernel has the odd Fourier coefficient $4p_0$, it is no longer flip-symmetric, and that framework does not
apply as stated.

\subsection{Results}\label{sec:results}

Two constants organize the results. Let
\[
p_t=0.0283016931\ldots
\]
be the unique root in $[0,\frac14]$ of $27p=(1-4p)^2(1-p)$, and let
\[
\ptc=\frac{7-3\sqrt5}{4}=0.0729490\ldots,
\]
the root of $p_1^2=p_0p_2$, that is, of $4p_0^2-14p_0+1=0$. Write
\begin{equation}\label{eq:c}
\kappa':=16p_0^2-2\lambda^3,\qquad a(p_0):=\frac{\kappa'}{2\lambda^2},\qquad
c(p_0):=a(p_0)-1=\frac23(1+8p_0)\Bigl(\frac{p_0p_2}{p_1^2}-1\Bigr),
\end{equation}
and
\begin{equation}\label{eq:rho-intro}
\rho:=\frac1{1+\lambda}+\frac{8p_0^2}{\lambda^2(1-\lambda^2)}>1
\end{equation}
(in Section~\ref{sec:bec}, $\rho=C(1,1)/(2\lambda^2)$ for the clause capacity $C$ of~\eqref{eq:C-intro}). The
coefficient $c(p_0)$ is negative on $[0,\ptc)$ and positive on $(\ptc,\frac14)$.

Every BMS (binary memoryless symmetric) channel $P$ is a mixture of binary symmetric channels whose random
reliability $\theta_P\in[0,1]$ is revealed, and its $\chi^2$-capacity is $\Cchi(P)=\E\theta_P^2$
(Section~\ref{sec:channels}). We write $M_k$ for the channel from the root value to the depth-$k$ data, and
$\BP^k(W)$ for the same channel when each depth-$k$ value is observed through a further BMS channel $W$; thus
$M_k=\BP^k(\Id)$. Reconstruction is possible if and only if $\lim_k\Cchi(M_k)>0$. The \emph{reconstruction
threshold} $\alpha_{\mathrm{rec}}(p_0)$ is the infimum of the densities $\alpha$ at which reconstruction is possible,
and $\kappa_{\mathrm{rec}}:=\alpha_{\mathrm{rec}}/\aKS$.

\begin{theorem}[KS tightness for small $p_0$]\label{thm:main-tight}
Let $0\le p_0\le0.0321$. Reconstruction is impossible for every $\alpha$ with $\kappa\le1$ and possible for
every $\alpha$ with $\kappa>1$. For $p_0\le p_t$ the proof is by hand; for $p_t<p_0\le0.0321$ it uses a
computer-assisted verification in exact rational interval arithmetic.
\end{theorem}

The endpoint $0.0321$ is where our verification stops (Section~\ref{sec:corT}); it is a limit of the method, not a
predicted transition. The cavity predictions and our own numerics (Section~\ref{sec:discussion}) suggest that
tightness extends to about $p_0=0.0725$.

\begin{theorem}[KS is not tight above $\ptc$]\label{thm:main-nontight}
Let $\ptc<p_0<\frac14$ and $a=a(p_0)$, and put
\[
h(x):=(1+ax)\bigl(1-x(1+ax)\bigr),\qquad T(p_0):=\frac{1}{\max_{x\ge0}h(x)}.
\]
Then $T(p_0)<1$, and reconstruction is possible for every $\alpha$ with $\kappa\ge T(p_0)$. Hence
$\alpha_{\mathrm{rec}}(p_0)\le T(p_0)\,\aKS(p_0)<\aKS(p_0)$. As $p_0\downarrow\ptc$,
$T(p_0)=1-c(p_0)^2/(8a(p_0))+O(c(p_0)^3)$.
\end{theorem}

Numerically, $T(0.08)=0.995068$, $T(0.10)=0.932445$ and $T(0.20)=0.275896$, rounded up. Exact rational
certificates give the sharper bounds $\kappa_{\mathrm{rec}}\le0.99234$, $0.88760$ and $0.06797$ at these points
(Table~\ref{tab:converse}).

The next theorem concerns \emph{robust} reconstruction~\cite{JansonMossel2004,GuPandey2024}, where the
leaves are observed through an arbitrary weak channel. Its threshold is KS for every $p_0\in[0,\frac14)$, and exactly at
the KS point the answer is decided by the sign of $c(p_0)$.

\begin{theorem}[Robust reconstruction and the sign of $c$]\label{thm:main-robust}
Let $0\le p_0<\frac14$.
\begin{enumerate}
\item[(a)] If $0<\kappa<1$, then every BMS channel $W$ with
$\Cchi(W)\le\varepsilon:=\min\bigl(1,(1-\kappa)/(\kappa(\rho-1))\bigr)$ satisfies $\Cchi(\BP^k(W))\to0$.
\item[(b)] If $\kappa>1$, then every BMS channel $W$ with $\Cchi(W)>0$ satisfies $\inf_k\Cchi(\BP^k(W))>0$.
\item[(c)] Let $\kappa=1$. If $p_0<\ptc$, there is an explicit $\varepsilon(p_0)\ge\min(10^{-3},|c(p_0)|/22)$
such that every BMS channel $W$ with $\Cchi(W)\le\varepsilon(p_0)$ satisfies $\Cchi(\BP^k(W))\to0$; for
$p_t<p_0<\ptc$ the value of $\varepsilon(p_0)$ is computer-assisted. If $p_0>\ptc$, every BMS channel $W$ with
$\Cchi(W)>0$ satisfies $\liminf_k\Cchi(\BP^k(W))\ge x_s(p_0)>0$, where $x_s=(\sqrt a-1)/a$ is the positive root of
$h(x)=1$.
\end{enumerate}
\end{theorem}

The case $p_0=\ptc$ of (c) is open. For $p_t<p_0<\ptc$, the explicit radius $\varepsilon(p_0)$ and the bound
$\min(10^{-3},|c|/22)$ rest on a computer-assisted verification in exact rational arithmetic
(Theorem~\ref{thm:M1}, which also gives a rate of decay); the existence of some radius $\varepsilon(p_0)>0$ also follows
by hand (Remark~\ref{rem:analytic-eps}). For $p_0\le p_t$ one may take $\varepsilon=1$ (Theorem~\ref{thm:A}).

The sign change of $c(p_0)$ has a simple meaning. Index the clause weights instead by the number $j$ of true
literals, $w_3=p_0$, $w_2=p_1$, $w_1=p_2$. By~\eqref{eq:c}, $c(p_0)<0$ if and only if $w_2^2>w_1w_3$, that is,
the weights are strictly log-concave in $j$. Equality holds when $w_j\propto\omega^j$ is a power law; within
the family~\eqref{eq:Q} this forces $\omega=(\sqrt5-1)/2$, which is the solution of
$1=(1+\omega)^2(1-\omega)$ defining $\gamma^*$ in~\cite[eq.~(17)]{KMZ2014}, so this is exactly the power-law
reweighting at $\gamma^*$; it gives $p_1=(\sqrt5-2)/2=0.1180340$ (Remark~\ref{rem:logconcave}). The coefficient
$c$ is the second-order term of the $\chi^2$-capacity recursion at the KS point.

\begin{proposition}[Second-order coefficient at KS]\label{prop:main-second}
Let $0\le p_0<\frac14$ and $\kappa=1$, and let $P$ be a BMS channel with $x=\Cchi(P)$.
\begin{enumerate}
\item[(a)] If $2\lambda^2x+\kappa'x^2\le\frac12$, then $\Cchi(\BP(P))\ge x+c(p_0)x^2-2a x^3-a^2x^4$.
\item[(b)] For every $\Lambda>0$ there is $C=C(p_0,\Lambda)$ such that, if $\E\theta_P^4\le\Lambda x^2$, then
\[
\bigl|\Cchi(\BP(P))-x-c(p_0)x^2\bigr|\le Cx^3 .
\]
\end{enumerate}
\end{proposition}

The hypothesis in (b) says that $P$ is close in shape to a binary symmetric channel and excludes, for example,
erasure channels. At $p_0=\ptc$ the planting is the product law conditioned on satisfaction, and the expansion
loses its second-order term. In a second-order (Landau-type) picture, as in the general mechanism described by
Ricci-Tersenghi, Semerjian and Zdeborov\'a~\cite[\S II.D]{RSZ2019}, the transition is expected to change from
continuous to discontinuous where the second-order coefficient changes sign; at this level this explains the
coincidence observed in~\cite{KMZ2014}. Whether the transition from exact leaves changes type exactly at $\ptc$
is not proved; a heuristic cubic term and population dynamics (Section~\ref{sec:numerics}) suggest that it changes
slightly below $\ptc$. Proposition~\ref{prop:main-second} does not by itself determine the global phase diagram, and
Theorem~\ref{thm:main-tight} covers only part of $[0,\ptc)$.

Near the XOR end, reconstruction holds far below KS.

\begin{theorem}[Reconstruction below KS near parity]\label{thm:main-parity}
Let $\mu_c\approx2.512862$ be the unique positive root of $2\mu+\mu^2=e^\mu-1$, and
$\alpha_1:=\mu_c/\bigl(3(1-e^{-\mu_c})^2\bigr)\approx0.991860$. For every $\alpha>\alpha_1$ there is
$\nu_0(\alpha)>0$ such that reconstruction is possible whenever $0<(1-4p_0)/2<\nu_0(\alpha)$.
\end{theorem}

Since $\kappa=\frac83\alpha\bigl(\frac{1-4p_0}{2}\bigr)^2\to0$ as $p_0\to\frac14$, Theorem~\ref{thm:main-parity}
gives reconstruction at densities that are bounded while $\aKS(p_0)\to\infty$. Theorem~\ref{thm:main-nontight}
already shows that KS is not tight on $(\ptc,\frac14)$, but its density bound $T(p_0)\aKS(p_0)$ diverges as
$p_0\to\frac14$; Theorem~\ref{thm:main-parity} gives a bound that stays below any $\alpha>\alpha_1$.

Table~\ref{tab:map} collects the rigorous picture along $p_0$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{0.5\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}@{}}
\toprule
range of $p_0$ & result & KS tight? \\
\midrule
$[0,p_t]$ & non-reconstruction at $\kappa\le1$ for every leaf channel (Thm.~\ref{thm:A}) & yes \\
$(p_t,0.0321]$ & non-reconstruction at $\kappa\le1$ (Cor.~\ref{cor:T}, computer-assisted) & yes \\
$(0.0321,\ptc)$ & robust non-reconstruction at $\kappa=1$ (some radius by hand, Rem.~\ref{rem:analytic-eps}; explicit radius computer-assisted, Thm.~\ref{thm:M1}); from exact leaves open & open \\
$\{\ptc\}$ & open at $\kappa=1$ & open \\
$(\ptc,\frac14)$ & robust reconstruction at $\kappa=1$ (Thm.~\ref{thm:R1}) & no; $\kappa_{\mathrm{rec}}\le T(p_0)<1$ (Thm.~\ref{thm:R2}) \\
near $\frac14$ & reconstruction for every $\alpha>\alpha_1$, where $\kappa\to0$ (Thm.~\ref{thm:B}) & no \\
\bottomrule
\end{tabular}
\caption{What is proved along the family~\eqref{eq:Q} for the Poisson hypertree broadcast. Off the KS
point, robust reconstruction holds for $\kappa>1$ and fails for $\kappa<1$ at every $p_0$
(Theorem~\ref{thm:main-robust}). ``Robust non-reconstruction'' means that all sufficiently weak leaf
channels lose the root information; it does not exclude reconstruction from exact leaves.}
\label{tab:map}
\end{table}

\subsection{Relation to earlier work}\label{sec:earlier}

For the binary symmetric channel on trees, KS is tight~\cite{EKPS2000}; Mossel~\cite{Mossel2001} showed that
for asymmetric binary channels and for symmetric channels on many symbols reconstruction can hold below
KS, and Borgs, Chayes, Mossel and Roch~\cite{BCMR2006} proved that KS is tight for binary asymmetric channels
on regular trees when the asymmetry is small enough. For the asymmetric Ising model on regular trees, Liu and
Ning~\cite[Theorems~I.1 and~I.2]{LiuNing2017} located the critical asymmetry: in their parametrization of the
channel, KS is not tight for any degree when $\Delta^2>(1-\theta)^2/3$, and it is tight for large degree when
$\Delta^2<(1-\theta)^2/3$. Janson and Mossel~\cite{JansonMossel2004} showed that the robust
reconstruction threshold of a Markov chain on a tree is given by the second eigenvalue, away from the
critical case. For hypertrees, Gu and Pandey~\cite[Theorem~7]{GuPandey2024} proved that robust
reconstruction is impossible below and at KS for the special hypertree broadcast, with an
$\varepsilon(r)>0$ that is not explicit, and Gu~\cite[Theorem~1]{Gu2026} proved KS tightness for that model
for $r=3,4$; see also~\cite{GuPolyanskiy2023}. Ricci-Tersenghi, Semerjian and Zdeborov\'a~\cite{RSZ2019}
explain, at the level of the cavity method, that the sign of the second-order coefficient of the
recursion at KS decides between continuous and first-order transitions~\cite[\S II.D]{RSZ2019}; their
analysis of $k$-wise interactions assumes invariance under a global spin reversal, so that all odd Fourier
coefficients vanish~\cite[\S V.A]{RSZ2019}. In~\eqref{eq:fourier} the odd coefficient $4p_0$ is non-zero,
and it enters the second-order coefficient through $\kappa'=(4p_0)^2-2\lambda^3$. For background on
reconstruction and its role for the clustering of solutions see~\cite{MezardMontanari2006}; for the
algorithmic side of planted satisfiability with a general clause distribution
see~\cite{FeldmanPerkinsVempala2018}. In their terminology, the first-order Fourier coefficients of~\eqref{eq:Q}
vanish and the second-order ones are proportional to $\lambda$, so its distribution
complexity~\cite[\S2.1 and \S3.4.1]{FeldmanPerkinsVempala2018} is $2$ for $p_0<\frac14$ and $3$ at $p_0=\frac14$.

We are not aware of a previous result establishing KS tightness for a hypertree broadcast whose clause kernel,
before gauging, is not flip-symmetric, nor of the explicit coefficient $c(p_0)$ and its identification with
log-concavity. We have also not found a previous proof of reconstruction below KS for this hypertree near the
parity point (Theorem~\ref{thm:main-parity}), although its technique is classical.
The following existing results are re-proved or adapted here. Proposition~\ref{prop:bec} re-proves the content of
Gu's BEC bound~\cite[Proposition~16]{Gu2026} for the gauged clause kernel of Lemma~\ref{lem:G}, using only the
generic facts on the less-noisy order~\cite[\S2.2 and Corollary~7]{Gu2026},
\cite{RoozbehaniPolyanskiy2019,PolyanskiyWu2017,MakurPolyanskiy2018}, and Theorem~\ref{thm:A} is Gu's argument for
$r=3$ applied to it (at $p_0=0$ it is Gu's proof). Theorem~\ref{thm:M1} follows the scheme of the proof
of~\cite[Theorem~7]{GuPandey2024} (a priori estimates, entry into a region of channels with controlled fourth
moment, and fine estimates there, \cite[Lemmas~12--14]{GuPandey2024}), with the clause step replaced by the
computation of Section~\ref{sec:gauge} and all constants made explicit. Theorem~\ref{thm:B} uses a recursive
majority estimator in the spirit of~\cite{Mossel2001}, where such estimators beat the second eigenvalue, including
for a channel with vanishing second eigenvalue~\cite[Proposition~5]{Mossel2001preprint}.

\subsection{Idea of the proofs}\label{sec:ideas}

\paragraph{A gauge that makes the clause channel symmetric.}
Gu's method works with BMS channels and compares them in the less-noisy order. For a clause, the natural
kernel maps the truth value of the parent literal to the truth values of the two child literals; it is
$B_+(y_1,y_2\mid x)=2Q(x,y_1,y_2)$. Because $Q(+++)=p_0\ne0=Q(---)$, this kernel is not symmetric under a
global sign flip. The remedy is to keep the parent's literal sign $s$ as part of the output. Since the parent
literal is true with probability $\frac12$ whatever the parent value, $s$ is a uniform bit independent of the
input, and the channel $x\mapsto(s,\text{children data})$ is BMS under $s\mapsto-s$ (Lemma~\ref{lem:G}). The
BP recursion then acts on BMS channels as in the symmetric case: the messages of the clauses below a variable
are combined by the $\star$-product, the channel formed by independent observations of the same bit
(Section~\ref{sec:channels}). For a clause whose children are seen through binary symmetric channels with
squared reliabilities $u,v$, its $\chi^2$-capacity is
\begin{equation}\label{eq:C-intro}
C(u,v)=\frac{\lambda^2(u+v)+\kappa'uv}{1-\lambda^2uv},\qquad \kappa'=16p_0^2-2\lambda^3
\end{equation}
(Lemma~\ref{lem:C}). The odd coefficient enters only through its square.

\paragraph{Small $p_0$: the erasure comparison.}
The erasure channel with the same $\chi^2$-capacity as a BMS channel $P$ is less noisy than
$P$~\cite[Lemma~2(3)]{RoozbehaniPolyanskiy2019}, \cite[Corollary~7]{Gu2026}. Following Gu, this gives
$\Cchi(\BP(P))\le1-\exp(-\kappa(x+(\rho-1)x^2))$ with $x=\Cchi(P)$. At $\kappa=1$ the right side is below $x$ on
$(0,1]$ when $\rho\le\frac32$, which is the condition $27p_0\le(1-4p_0)^2(1-p_0)$, that is, $p_0\le p_t$
(Theorem~\ref{thm:A}). At $p_0=0$ the inequality has no slack at second order. For small $p_0>0$ the pair
correlation $\lambda^2$ decreases at first order in $p_0$, while the three-body contribution to $C(1,1)$ is of second
order, so the family moves into the admissible region before leaving it at $p_t$.

\paragraph{The second-order coefficient and its sign.}
Beyond $p_t$ the erasure comparison loses at second order: it credits a pair of clause messages with only
part of the second-order loss under the $\star$-product. The exact expansion of
$x\mapsto\Cchi(\BP(P))$ at KS has second-order coefficient $c(p_0)$ (Proposition~\ref{prop:main-second}). Its
lower half holds for every channel, because the two second-order remainders, in the clause step and in the
$\star$-product, are both non-negative (Theorem~\ref{thm:L}). Its upper half needs a fourth-moment bound
$\E\theta_P^4\le\Gamma(\E\theta_P^2)^2$.

\paragraph{Criticality for $p_0<\ptc$: a two-moment invariant region.}
To prove robust non-reconstruction at KS we follow Gu and Pandey. On the region
$\{x\le\varepsilon,\ \E\theta_P^4\le\Gamma x^2\}$ the one-step map satisfies the upper bound
$\Cchi(\BP(P))\le x+cx^2+E_3x^3$, and the fourth moment stays controlled. When $c<0$ and $\varepsilon E_3<|c|$ the
region is invariant and $x\to0$, and when $\varepsilon E_3\le|c|/2$ the decay is at least like $2/(j|c|)$ after $j$
steps (Lemma~\ref{lem:fine}). Starting from an arbitrary channel $W$ with $x_0=\Cchi(W)\le\varepsilon$,
$O(\log(1/x_0))$ steps bring the ratio $\E\theta^4/x^2$ below $\Gamma$ while $x$ at most doubles
(Lemma~\ref{lem:entry}). All constants are explicit; the inequalities they must satisfy are verified on
twenty boxes covering $[0,0.073]$ in exact rational arithmetic, which gives the explicit $\varepsilon(p_0)$ of
Theorem~\ref{thm:main-robust}(c) (Theorem~\ref{thm:M1}). For $p_t<p_0\le0.0321$, iterating the erasure bound
from exact leaves brings $\Cchi(M_k)$ below $\varepsilon(p_0)$ in finitely many steps, which proves
Theorem~\ref{thm:main-tight} there (Corollary~\ref{cor:T}). This last step needs the erasure bound to have no fixed
point above the radius, and its verification first fails just above $0.0321$.

\paragraph{The converse for $p_0>\ptc$: a lower envelope.}
The lower half of the expansion is an explicit envelope,
$\Cchi(\BP(P))\ge\frac12\bigl(1-e^{-2\kappa x(1+ax)}\bigr)$ for $2\lambda^2x+\kappa'x^2\le\frac12$, valid for every
BMS channel and every $\kappa$ (Theorem~\ref{thm:L}). When $c>0$ the envelope at $\kappa=1$ exceeds the
identity near $0$, which gives robust reconstruction at KS (Theorem~\ref{thm:R1}). A single point $x_0$ with
$\kappa h(x_0)\ge1$ gives an invariant interval $[x_0,1]$ for the envelope, which proves
Theorem~\ref{thm:main-nontight} (Theorem~\ref{thm:R2}). For $\kappa>1$ the same envelope gives robust
reconstruction at every $p_0$ (Corollary~\ref{cor:R3}).

\paragraph{Near parity.}
The product of the three literal signs of a clause equals the product of the three planted values times the
parity $t_1t_2t_3$ of the truth pattern, and the parity is $+1$ except with probability $(1-4p_0)/2$. Each clause
whose two children are already estimated therefore casts a vote for the parent, and a recursive majority of these
votes keeps the error below $\frac12$ when the noise is small and the mean number of usable clauses exceeds $\mu_c$
(Theorem~\ref{thm:B}).

\subsection{Organization}\label{sec:organization}

Section~\ref{sec:model} defines the model, the channel notions and the reconstruction criteria.
Section~\ref{sec:gauge} proves the gauge reduction and the exact one-clause identities. Section~\ref{sec:bec}
contains the erasure comparison: Theorem~\ref{thm:main-tight} for $p_0\le p_t$, an explicit non-reconstruction bound
below KS for every $p_0$, and Theorem~\ref{thm:main-robust}(a). Section~\ref{sec:second} proves the one-step moment
bounds, the lower envelope and Proposition~\ref{prop:main-second}. Section~\ref{sec:critical} proves robust
non-reconstruction at KS for $p_0<\ptc$ and completes Theorem~\ref{thm:main-tight}.
Section~\ref{sec:converse} proves Theorem~\ref{thm:main-nontight} and Theorem~\ref{thm:main-robust}(b) and the
case $p_0>\ptc$ of~(c). Section~\ref{sec:parity} proves Theorem~\ref{thm:main-parity}. Section~\ref{sec:discussion}
records numerical evidence on the open range and open problems. Appendix~\ref{app:computer} describes the
computer-assisted verifications.

\section{Model and notation}\label{sec:model}

\subsection{Planted 3-SAT with a prescribed clause distribution}\label{sec:planted}

Fix $n$, a density $\alpha>0$ and a law $Q$ on $\{\pm1\}^3$ with $Q(---)=0$. Draw $x^*$ uniformly from
$\{\pm1\}^n$, and then $m=\lfloor\alpha n\rfloor$ clauses independently given $x^*$: each clause chooses a
uniformly random $3$-subset $\{i_1,i_2,i_3\}$ of $[n]$ and literal signs $q\in\{\pm1\}^3$ such that the truth
pattern $t=(q_kx^*_{i_k})_k$ has law $Q$, independently of the $3$-subset. Every clause is satisfied by $x^*$
because $Q(---)=0$. The literal signs at a variable carry information about its planted value through the
one-body coefficients $\E t_k$; the following lemma identifies the plantings in which these vanish.

\begin{lemma}[Exchangeable plantings without local field]\label{lem:classification}
Let $Q$ be an exchangeable law on $\{\pm1\}^3$ with $Q(---)=0$, and write $Q(t)=w_j$ when $t$ has $j$
entries equal to $+1$, so that $w_3+3w_2+3w_1=1$. Then
\[
\E t_k=w_3+w_2-w_1,\qquad \E t_kt_l=w_3-w_2-w_1\quad(k\ne l).
\]
If $\E t_k=0$, then $\E t_kt_l=-2w_2\le0$, with equality if and only if $w_2=0$ and $w_1=w_3=\frac14$, the
uniform law on patterns with an even number of $-1$ entries. The laws with $\E t_k=0$ are exactly the
laws~\eqref{eq:Q} with $p_0=w_3\in[0,\frac14]$, $p_1=w_2$ and $p_2=w_1$.
\end{lemma}

\begin{proof}
A fixed coordinate equals $+1$ in the pattern $+++$, in two of the three patterns with two $+1$ entries and in
one of the three patterns with one $+1$ entry. A fixed pair product equals $+1$ in $+++$, in one pattern with
two $+1$ entries and in one pattern with one $+1$ entry. This gives both formulas. If $\E t_k=0$, then
$w_1=w_3+w_2$, so $\E t_kt_l=-2w_2$, and the normalization becomes $4w_3+6w_2=1$. Hence $w_2=(1-4w_3)/6$ and
$w_1=(1+2w_3)/6$, with $0\le w_3\le\frac14$, which is~\eqref{eq:Q}. Equality $w_2=0$ means $w_3=w_1=\frac14$.
\end{proof}

We call~\eqref{eq:Q} the CDC planting (for clause distribution control); it is the family
of~\cite[p.~2]{Barthel2002} obtained by requiring the absence of a local field. Its Fourier expansion is
\begin{equation}\label{eq:Q-fourier}
Q(t)=\tfrac18\bigl(1+\lambda(t_1t_2+t_1t_3+t_2t_3)+\gamma\,t_1t_2t_3\bigr),\qquad \lambda=\tfrac{4p_0-1}{3},\quad \gamma:=4p_0,
\end{equation}
as one checks on the four classes of patterns. Throughout, $p_0\in[0,\frac14)$, so that $\lambda\in[-\frac13,0)$,
and we use the abbreviations
\begin{equation}\label{eq:constants}
\kappa'=\gamma^2-2\lambda^3=16p_0^2+2|\lambda|^3\ge0,\qquad a=\frac{\kappa'}{2\lambda^2},\qquad c=a-1,\qquad
\dKS=\frac1{2\lambda^2}.
\end{equation}
The identity in~\eqref{eq:c} follows from $\lambda=-2p_1$ and
\begin{equation}\label{eq:c-factor}
16p_0^2-2\lambda^2(1+\lambda)=-\tfrac4{27}(1+8p_0)(4p_0^2-14p_0+1),\qquad 4p_0^2-14p_0+1=36(p_1^2-p_0p_2).
\end{equation}
The roots of $4p_0^2-14p_0+1$ are $(7\mp3\sqrt5)/4$, so $c<0$ on $[0,\ptc)$ and $c>0$ on $(\ptc,\frac14)$. Since
$\lambda$ is increasing in $p_0$ and $\lambda(\ptc)=2-\sqrt5$, the condition $p_0<\ptc$ is equivalent to
$\lambda<2-\sqrt5$, that is, $|\lambda|>\sqrt5-2$.

\subsection{The hypertree broadcast and reconstruction}\label{sec:broadcast}

Let $d>0$. The Poisson hypertree is the Galton--Watson tree in which the root $o$ and every variable have
$\Pois(d)$ child clauses, independently, and every clause has two child variables. The labels are generated
from the root down: $x_o$ is uniform on $\{\pm1\}$, and for each clause $e$ with parent $u$ and children
$v,w$, independently of everything else, $(x_v,x_w)$ is uniform on $\{\pm1\}^2$ and $t^e\sim Q$, and the
literal signs of $e$ are $q^e=(q^e_u,q^e_v,q^e_w)=(t^e_1x_u,t^e_2x_v,t^e_3x_w)$. Equivalently,
\begin{equation}\label{eq:clause-law}
\Pp\bigl(q^e,x_v,x_w\bigm|x_u\bigr)=\tfrac14\,Q\bigl(q^e_ux_u,q^e_vx_v,q^e_wx_w\bigr).
\end{equation}
This is the local description of the formula of Section~\ref{sec:planted} around a variable, with $d=3\alpha$;
we work with the tree only. Let $\mathcal T_k$ be the tree up to the variables at depth $k$ and $L_k$ the set of those
variables. The depth-$k$ data is $D_k=(\mathcal T_k,(q^e)_{e\in\mathcal T_k},(x_v)_{v\in L_k})$, and $M_k$ denotes the
channel $x_o\mapsto D_k$. For a channel $W$ with input $\{\pm1\}$ we write $\BP^k(W)$ (or $\BP^k_d(W)$) for the
channel obtained by replacing each $x_v$, $v\in L_k$, by an independent output of $W(\cdot\mid x_v)$; thus
$M_k=\BP^k(\Id)$. This notation is justified by Lemma~\ref{lem:G}, which shows that these channels are
iterates of one operator $\BP$.

\begin{definition}[Reconstruction]\label{def:recon}
Reconstruction is \emph{possible} if $\lim_{k\to\infty}\Cchi(M_k)>0$ and \emph{impossible} otherwise. The
reconstruction threshold is $\alpha_{\mathrm{rec}}(p_0)=\inf\{\alpha:\text{reconstruction is possible}\}$, and
$\kappa_{\mathrm{rec}}=\alpha_{\mathrm{rec}}/\aKS$.
\end{definition}

The limit exists because $M_{k+1}$ is a degradation of $M_k$: given the depth-$k$ values, the depth-$(k+1)$
data is generated by fresh randomness. The criterion agrees with the usual one in total variation. If $\Theta$
is the posterior mean of $x_o$ given $D_k$ under the uniform prior, the total variation distance between the
laws of $D_k$ given $x_o=+1$ and $x_o=-1$ is $\E|\Theta|$, and $\Cchi(M_k)=\E\Theta^2$; since
$\E\Theta^2\le\E|\Theta|\le(\E\Theta^2)^{1/2}$, the two quantities tend to zero together. For the equivalence with
mutual information on trees see~\cite[Definition~2.1 and Proposition~2.1]{Mossel2004survey}. By Lemma~\ref{lem:R}
below, reconstruction is monotone in $\alpha$, so it is possible for every $\alpha>\alpha_{\mathrm{rec}}$.

\begin{definition}[Robust reconstruction, following~\cite{JansonMossel2004,GuPandey2024}]\label{def:robust}
Fix $p_0$ and $d$. We say that \emph{robust non-reconstruction} holds if there is an $\varepsilon>0$ such that
$\lim_k\Cchi(\BP^k(W))=0$ for every BMS channel $W$ with $\Cchi(W)\le\varepsilon$. We say that \emph{robust reconstruction}
holds if $\inf_k\Cchi(\BP^k(W))>0$ for every BMS channel $W$ with $\Cchi(W)>0$.
\end{definition}

The first notion is the one of~\cite[p.~5]{GuPandey2024}. The two notions exclude each other, since binary
symmetric channels with arbitrarily small positive capacity exist. Robust non-reconstruction does not by itself
exclude reconstruction from exact leaves.

\subsection{Channels}\label{sec:channels}

All channels have input alphabet $\{\pm1\}$ unless stated otherwise. A channel $P:\{\pm1\}\to\mathcal Y$ is
\emph{binary memoryless symmetric} (BMS) if there is a measurable involution $\sigma$ of $\mathcal Y$ with
$P(\sigma y\mid x)=P(y\mid -x)$. Every BMS channel is equivalent to a mixture of binary symmetric channels whose
component is revealed~\cite[\S2.1]{Gu2026}: there is a random variable $\theta_P\in[0,1]$, the
\emph{reliability}, such that $P$ is equivalent to observing $\theta_P$ and the input passed through
$\BSC_{(1-\theta_P)/2}$. Under a uniform input, the posterior mean $\Theta=\E[x\mid Y]$ satisfies $|\Theta|\sim\theta_P$,
and given $|\Theta|=\theta$ the sign of $\Theta$ agrees with $x$ with probability $(1+\theta)/2$. We use the moments
\[
\Cchi(P)=\E\theta_P^2,\qquad y(P)=\E\theta_P^4\le\Cchi(P);
\]
$\Cchi(P)$ is the $\chi^2$-mutual information between a uniform input and the output~\cite[eq.~(26)]{Gu2026}.
The binary symmetric channel $\BSC_\delta$ has $\theta=1-2\delta$. The erasure channel $\BEC_\varepsilon$ erases with
probability $\varepsilon$ and has $\theta\in\{0,1\}$, $\Cchi(\BEC_\varepsilon)=1-\varepsilon$. We write $\Id$ for the noiseless
channel and $0$ for the trivial one.

For channels $P_1,P_2$ we use the product $P_1\times P_2$ (independent inputs), the $\star$-product $P_1\star P_2$
(one input, independent outputs), composition $P\circ R$, and mixtures $\E_JP_J$ in which the index $J$ is
drawn independently of the input and revealed. For BMS channels the posterior means combine as
$\Theta_{A\star B}=(\Theta_A+\Theta_B)/(1+\Theta_A\Theta_B)$, since log-likelihood ratios add.

A channel $P'$ is a \emph{degradation} of $P$, written $P'\degle P$, if $P'=\Phi\circ P$ for a channel $\Phi$. We say
that $P$ is \emph{less noisy} than $P'$, written $P'\lnle P$, if $P$ and $P'$ have the same input alphabet and
$I(\sigma,P'\circ R)\le I(\sigma,P\circ R)$ for all channels $R$ into that alphabet and all laws $\sigma$ of the input of
$R$~\cite[Definition~5]{Gu2026}. Degradation implies the less-noisy relation, by data processing. We use the
following properties.
\begin{enumerate}
\item[(L1)] If $P'\lnle P$, then the $\chi^2$-mutual information is ordered in the same way: for all $\sigma$ and $R$,
$I_{\chi^2}(\sigma,P'\circ R)\le I_{\chi^2}(\sigma,P\circ R)$. This follows from the characterization of the less-noisy
order by $\chi^2$-divergences between output laws~\cite[Theorem~1]{MakurPolyanskiy2018} (see
also~\cite[eq.~(28)]{Gu2026}), because $I_{\chi^2}(\sigma,P\circ R)=\sum_w\sigma(w)\,\chi^2(R_wP\,\|\,(\sigma R)P)$, where $R_w$ is the
law of the output of $R$ on input $w$. In particular $\Cchi(P')\le\Cchi(P)$.
\item[(L2)] The relation is preserved by products~\cite[Proposition~16]{PolyanskiyWu2017}, and by pre-composition,
$\star$-products and mixtures with an input-independent revealed index. Pre-composition is immediate from the
definition, since $(P\circ R')\circ R=P\circ(R'\circ R)$. For a mixture, the chain rule gives
$I(V;(J,Y))=I(V;J)+I(V;Y\mid J)=\sum_j\Pp(J=j)\,I(V;Y\mid J=j)$ because $J$ is independent of $V$, and each term is
ordered. For $\star$-products, if $V\to X$ and $Y_1,Y_2$ are the outputs of $P_1,P_2$ on input $X$, the chain rule gives
$I(V;Y_1,Y_2)=I(V;Y_2)+I(V;Y_1\mid Y_2)$; conditionally on $Y_2$ the pair $(V,X)$ has a law that does not depend on
the first channel, so replacing $P_1$ by a less noisy channel can only increase the second term, and then the
same argument applies to $P_2$. The same properties hold for degradation~\cite[\S2.2]{Gu2026}.
\end{enumerate}
Erasure channels are ordered by degradation, $\BEC_{\varepsilon'}\degle\BEC_\varepsilon$ for $\varepsilon\le\varepsilon'$. The key comparison
is~\cite[Lemma~2(3), eq.~(30)]{RoozbehaniPolyanskiy2019}, see also~\cite[Corollary~7, eq.~(33)]{Gu2026}:
\begin{equation}\label{eq:cor7}
P\lnle\BEC_{1-\Cchi(P)}\qquad\text{for every BMS channel }P,
\end{equation}
that is, the erasure channel with the same $\chi^2$-capacity is less noisy than $P$. It can also be derived
from~\cite{PolyanskiyWu2017}. Write $s_{\chi^2}(P)$ for the contraction coefficient of $\chi^2$-divergence, the
supremum over pairs of input laws of $\chi^2(\sigma P\|\sigma' P)/\chi^2(\sigma\|\sigma')$~\cite[eqs.~(5)--(6)]{PolyanskiyWu2017}.
For binary input it equals the contraction coefficient $s_{\mathrm{KL}}(P)$ of KL-divergence~\cite[Theorem~21]{PolyanskiyWu2017},
and $P$ is dominated in the less-noisy order by the erasure channel with erasure probability
$1-s_{\mathrm{KL}}(P)$~\cite[Proposition~15]{PolyanskiyWu2017}. It remains to note that
$s_{\chi^2}(P)=\Cchi(P)$ for BMS $P$. For $\sigma=(x,1-x)$ and $\sigma'=(y,1-y)$, a binary symmetric channel with
reliability $\theta$ maps $\sigma$ and $\sigma'$ to laws with $\Pp(+)=\frac12(1+\theta(2x-1))$ and $\frac12(1+\theta(2y-1))$, so
$\chi^2(\sigma\BSC\|\sigma'\BSC)=4\theta^2(x-y)^2/(1-(1-2y)^2\theta^2)$, while $\chi^2(\sigma\|\sigma')=(x-y)^2/(y(1-y))$. Averaging over
the revealed component and writing $m_y=(1-2y)^2$, so that $4y(1-y)=1-m_y$, the ratio is
$\E[(1-m_y)\theta_P^2/(1-m_y\theta_P^2)]\le\E\theta_P^2$, with equality at $y=\frac12$.

\section{The gauge reduction and one-clause identities}\label{sec:gauge}

This section reduces the broadcast to a recursion on BMS channels and records the exact identities for one
clause and for one $\star$-product on which all later estimates rest.

\subsection{Gauge reduction}\label{sec:gauge-red}

For a channel $P$ define
\[
B_+(y_1,y_2\mid x):=2Q(x,y_1,y_2),\qquad K_P:=\Sym\bigl((P\times P)\circ B_+\bigr),
\]
\[
\BP(P)=\BP_d(P):=\E_{b\sim\Pois(d)}K_P^{\star b},
\]
where, for a channel $K$, $\Sym(K)$ is the channel $x\mapsto(s,Y)$ with $s$ uniform on $\{\pm1\}$ and independent
of $x$, and $Y\sim K(\cdot\mid sx)$. The kernel $B_+$ is a channel because $\sum_{y}2Q(\pm1,y)=2\,\Pp(t_1=\pm1)=1$.
In words, $B_+$ maps the truth value of the parent literal to the truth values of the child literals, and
$\Sym$ reveals the parent's literal sign. The kernel $B_+$ is not symmetric under the global flip, since
$B_+(++\mid+)=2p_0$ while $B_+(--\mid-)=0$.

\begin{lemma}[Gauge reduction]\label{lem:G}
Let $W$ be a BMS channel.
\begin{enumerate}
\item[(i)] For every $k$, the channel from $x_o$ to the depth-$k$ data with leaves observed through $W$ is BMS;
the involution flips the literal signs $q^e_o$ of the root in all root clauses.
\item[(ii)] This channel is $\BP^k(W)$, the $k$th iterate of $\BP$ applied to $W$. In particular
$M_{k+1}=\BP(M_k)$ and $M_k=\BP^k(\Id)$.
\item[(iii)] For every channel $P$, $K_P$ is BMS, with involution $(s,Y)\mapsto(-s,Y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By~\eqref{eq:clause-law}, the likelihood of the data is a sum over the internal values of a product of
factors $\frac14Q(q^ex^e)$ over clauses and factors $W(z_v\mid x_v)$ over leaves, where $q^ex^e$ is the
coordinatewise product. The root value enters only through the products $q^e_o x_o$, so flipping $x_o$
together with all $q^e_o$ leaves every factor unchanged. This holds for every $Q$.

(ii) We prove the one-step statement: if $N$ is the channel for depth $k$ with leaf channel $W$, which is BMS by
(i) (for $k=0$, $N=W$), then the depth-$(k+1)$ channel is $\BP(N)$. Consider one root clause with children $v,w$
and subtree data $D_v,D_w$, and let $\sigma$ be the involution of $N$. Put $D'_v=\sigma(D_v)$ if $q_v=-1$ and $D'_v=D_v$
otherwise, and define $D'_w$ likewise; this is a bijection of the data. Since $N(\sigma D\mid x)=N(D\mid-x)$, the
substitution $y_v=q_vx_v$, $y_w=q_wx_w$ gives
\[
\Pp\bigl(q_o,q_v,q_w,D'_v,D'_w\bigm|x\bigr)=\tfrac14\sum_{y_v,y_w}Q(q_o x,y_v,y_w)\,N(D'_v\mid y_v)\,N(D'_w\mid y_w).
\]
The right side does not depend on $(q_v,q_w)$, so these are independent fair coins, independent of the rest, and
can be discarded. Summing out the data, $\Pp(q_o=s\mid x)=\Pp(t_1=sx)=\frac12$, and given $q_o=s$ the gauged
data has law $((N\times N)\circ B_+)(\cdot\mid sx)$. So one root clause is the channel $K_N$. Distinct root clauses
are conditionally independent given $x$, which gives a $\star$-product, and their number is $\Pois(d)$ and
independent of $x$, which gives the mixture.

(iii) $\Sym(K)((-s,Y)\mid-x)=\frac12K(Y\mid sx)=\Sym(K)((s,Y)\mid x)$.
\end{proof}

Since every BMS channel is a mixture of binary symmetric channels with revealed component, $K_P$ for a BMS
channel $P$ is the mixture, over independent reliabilities $\theta_1,\theta_2$ of $P$, of the channels
\[
K_{r_1,r_2}:=\Sym\bigl((\BSC_{(1-r_1)/2}\times\BSC_{(1-r_2)/2})\circ B_+\bigr),\qquad r_1=\theta_1,\ r_2=\theta_2 .
\]
The recursion is monotone in the degree and in the leaf channel.

\begin{lemma}[Monotonicity]\label{lem:R}
\begin{enumerate}
\item[(a)] If $P\degle P'$, then $\BP_d(P)\degle\BP_d(P')$.
\item[(b)] If $d\le d'$, then $\BP_d(P)\degle\BP_{d'}(P)$.
\item[(c)] If $d\le d'$, then $\BP_d^k(W)\degle\BP_{d'}^k(W)$ for every $k$ and every BMS channel $W$; hence
$\Cchi(\BP^k_d(W))\le\Cchi(\BP^k_{d'}(W))$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $P=\Phi\circ P'$, then $(P\times P)\circ B_+=(\Phi\times\Phi)\circ(P'\times P')\circ B_+$, and applying
$\Phi\times\Phi$ to $Y$ while keeping $s$ shows $K_P\degle K_{P'}$. Degradation is preserved by $\star$-products and
mixtures. (b) A $\Pois(d')$ variable is the sum of independent $\Pois(d)$ and $\Pois(d'-d)$ variables, so
$\BP_{d'}(P)=\BP_d(P)\star\BP_{d'-d}(P)$, and discarding the second factor is a degradation. (c) By induction,
$\BP_d^{k+1}(W)=\BP_d(\BP_d^kW)\degle\BP_d(\BP_{d'}^kW)\degle\BP_{d'}(\BP_{d'}^kW)$, using (a) and then (b). The
$\chi^2$-capacity is monotone under degradation.
\end{proof}

\subsection{One clause}\label{sec:one-clause}

\begin{lemma}[Clause $\chi^2$-capacity]\label{lem:C}
Let $r_1,r_2\in[0,1]$, $u=r_1^2$, $v=r_2^2$. The output $(s,z_1,z_2)$ of $K_{r_1,r_2}$ has law
\begin{equation}\label{eq:clause-output}
\Pp\bigl((s,z)\bigm|x\bigr)=\tfrac18\Bigl[1+\lambda r_1r_2\,z_1z_2+sx\bigl(\lambda(r_1z_1+r_2z_2)+\gamma r_1r_2\,z_1z_2\bigr)\Bigr],
\end{equation}
its posterior mean is $s\,\theta_K(z)$ with
$\theta_K(z)=\bigl[\lambda(r_1z_1+r_2z_2)+\gamma r_1r_2\,z_1z_2\bigr]/(1+\lambda r_1r_2\,z_1z_2)$, and
\begin{equation}\label{eq:C}
\Cchi(K_{r_1,r_2})=C(u,v):=\frac{\lambda^2(u+v)+\kappa'uv}{1-\lambda^2uv}.
\end{equation}
For a BMS channel $P$, $\Cchi(K_P)=\E\,C(\theta_1^2,\theta_2^2)$ with $\theta_1,\theta_2$ independent copies of
$\theta_P$. In particular
\begin{equation}\label{eq:c1c2}
c_1:=C(1,0)=\lambda^2,\qquad c_2:=C(1,1)=\frac{2\lambda^2}{1+\lambda}+\frac{16p_0^2}{1-\lambda^2}.
\end{equation}
\end{lemma}

\begin{proof}
By~\eqref{eq:Q-fourier}, $B_+(y\mid x')=\frac14\bigl(1+\lambda x'(y_1+y_2)+\lambda y_1y_2+\gamma x'y_1y_2\bigr)$.
Observing $y_1,y_2$ through the binary symmetric channels means multiplying by
$\frac14(1+r_1z_1y_1)(1+r_2z_2y_2)$ and summing over $y$; this replaces $y_i$ by $r_iz_i$ in the
bracket and gives $\Pp(z\mid x')=\frac14[1+\lambda x'(r_1z_1+r_2z_2)+\lambda r_1r_2\,z_1z_2+\gamma x'r_1r_2\,z_1z_2]$. With
$x'=sx$ and the factor $\frac12$ for $s$ we obtain~\eqref{eq:clause-output}, and the posterior mean of $x$ under a
uniform prior follows. The output marginal is $\frac18(1+\lambda r_1r_2\,w)$ with $w=z_1z_2$, so
$\Cchi(K_{r_1,r_2})=\sum_z\frac14[\lambda(r_1z_1+r_2z_2)+\gamma r_1r_2\,w]^2/(1+\lambda r_1r_2w)$. The two terms with $w=1$ add
up to $[\lambda^2(r_1+r_2)^2+\gamma^2u v]/(2(1+\lambda r_1r_2))$, and the two with $w=-1$ to
$[\lambda^2(r_1-r_2)^2+\gamma^2uv]/(2(1-\lambda r_1r_2))$. Over the common denominator $2(1-\lambda^2uv)$ the numerator is
$2\lambda^2(u+v)-4\lambda^3uv+2\gamma^2uv$, which is~\eqref{eq:C}. The statement for BMS $P$ holds because $K_P$
is a mixture of the $K_{r_1,r_2}$ with revealed component and $\Cchi$ is linear in such mixtures. Finally
$C(1,1)=(2\lambda^2-2\lambda^3+\gamma^2)/(1-\lambda^2)$.
\end{proof}

The odd coefficient $\gamma=4p_0$ enters~\eqref{eq:C} only through $\gamma^2$. Since $\kappa'\ge0$, $C$ is
non-decreasing in $u$ and in $v$, so $\Cchi(K_P)\le c_2$ for every $P$. We also need the fourth moment of one
clause and bounds on both moments. Write $\Sigma=u+v$ and $\Pi=uv$, and note $\Pi\le\Sigma/2$ and $\Sigma\le2$.

\begin{lemma}[Clause moment bounds]\label{lem:K}
Let $C_x:=\lambda^2(\lambda^2+\kappa'/2)/(1-\lambda^2)$ and
\[
C_D:=\frac{24\lambda^6+(6\gamma^2\lambda^2+\gamma^4/2)(1+3\lambda^2)+|\lambda|(3+\lambda^2)(4\lambda^4+6\gamma^2\lambda^2)}{(1-\lambda^2)^3}.
\]
\begin{enumerate}
\item[(i)] $C(u,v)\ge\lambda^2\Sigma+\kappa'\Pi$.
\item[(ii)] $C(u,v)\le\lambda^2\Sigma+\kappa'\Pi+C_x\,\Pi \Sigma$.
\item[(iii)] $\E\theta_K^4=D(u,v)$ for $K=K_{r_1,r_2}$, where
$D(1-\lambda^2\Pi)^3=N_1(1+3\lambda^2\Pi)+|\lambda|(3+\lambda^2\Pi)N_2$ with
$N_1=\lambda^4(\Sigma^2+4\Pi)+6\gamma^2\lambda^2\Pi \Sigma+\gamma^4\Pi^2$ and $N_2=4\lambda^4\Pi \Sigma+12\gamma^2\lambda^2\Pi^2$.
\item[(iv)] $D(u,v)\le\lambda^4(u^2+6uv+v^2)+C_D\,\Pi \Sigma$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The numerator of $C$ is non-negative and $0<1-\lambda^2\Pi\le1$. (ii) We have
$C-(\lambda^2\Sigma+\kappa'\Pi)=(\lambda^2\Sigma+\kappa'\Pi)\lambda^2\Pi/(1-\lambda^2\Pi)\le\lambda^2\Pi (\lambda^2\Sigma+\kappa'\Pi)/(1-\lambda^2)$, and
$\Pi\le \Sigma/2$ gives the bound.

(iii) By Lemma~\ref{lem:C}, $\E\theta_K^4=\sum_z\frac14(1+\lambda r_1r_2\,z_1z_2)\theta_K(z)^4$. Put $A=\lambda(r_1+r_2)$,
$B=\lambda(r_1-r_2)$, $G=\gamma r_1r_2$ and $\zeta=\lambda r_1r_2$. The two outputs with $z_1z_2=1$ contribute
$\frac12(A^4+6A^2G^2+G^4)/(1+\zeta)^3$ and the two with $z_1z_2=-1$ contribute $\frac12(B^4+6B^2G^2+G^4)/(1-\zeta)^3$.
Over the denominator $(1-\zeta^2)^3$, write $(1\mp\zeta)^3=(1+3\zeta^2)\mp\zeta(3+\zeta^2)$ and use
$A^4+B^4=2\lambda^4(\Sigma^2+4\Pi)$, $A^2+B^2=2\lambda^2\Sigma$, $A^4-B^4=8\lambda^4r_1r_2\,\Sigma$, $A^2-B^2=4\lambda^2r_1r_2$ and $G^2=\gamma^2\Pi$.
The even part gives $N_1(1+3\lambda^2\Pi)$ and the odd part gives $-\lambda(3+\lambda^2\Pi)N_2=|\lambda|(3+\lambda^2\Pi)N_2$.

(iv) Put $\xi=\lambda^2\Pi\in[0,\lambda^2]$. Then $D-\lambda^4(\Sigma^2+4\Pi)$ equals
\[
\frac{\lambda^4(\Sigma^2+4\Pi)\bigl((1+3\xi)-(1-\xi)^3\bigr)+(6\gamma^2\lambda^2\Pi \Sigma+\gamma^4\Pi^2)(1+3\lambda^2\Pi)+|\lambda|(3+\lambda^2\Pi)N_2}{(1-\xi)^3}.
\]
Use $(1+3\xi)-(1-\xi)^3=6\xi-3\xi^2+\xi^3\le6\xi$, $\Pi (\Sigma^2+4\Pi)\le4\Pi \Sigma$ (from $\Sigma\le2$ and $\Pi\le \Sigma/2$) and
$\Pi^2\le \Pi \Sigma/2$. The numerator is then at most $(1-\lambda^2)^3C_D\,\Pi \Sigma$, and $(1-\xi)^3\ge(1-\lambda^2)^3$.
Finally $\Sigma^2+4\Pi=u^2+6uv+v^2$.
\end{proof}

For a BMS channel $P$ write $x=\Cchi(P)$, $y=\E\theta_P^4$, and $x'=\Cchi(K_P)$, $y'=\E\theta_{K_P}^4$. With $u,v$
independent copies of $\theta_P^2$ we have $\E[uv(u+v)]=2xy$ and $\E[u^2+6uv+v^2]=2y+6x^2$, so
Lemma~\ref{lem:K} gives
\begin{equation}\label{eq:K}
2\lambda^2x+\kappa'x^2\le x'\le2\lambda^2x+\kappa'x^2+2C_xxy,\qquad y'\le\lambda^4(2y+6x^2)+2C_Dxy.
\end{equation}

\subsection{One \texorpdfstring{$\star$}{star}-product}\label{sec:one-star}

\begin{lemma}[$\star$-product identities]\label{lem:S}
Let $A,B$ be BMS channels, let $U_1=\theta_A^2$ and $U_2=\theta_B^2$ be independent, and let $\Theta$ be the posterior mean
of $A\star B$.
\begin{enumerate}
\item[(i)] $\E[\Theta^2\mid U_1,U_2]=h_2(U_1,U_2):=(U_1+U_2-2U_1U_2)/(1-U_1U_2)$, extended by $h_2(1,1)=1$, and
\[
U_1+U_2-2U_1U_2\le h_2(U_1,U_2)\le U_1+U_2-2U_1U_2+U_1U_2(U_1+U_2)\le U_1+U_2 .
\]
\item[(ii)] $\E[\Theta^4\mid U_1,U_2]=h_4(U_1,U_2)$, where
\[
h_4(U_1,U_2):=\frac{(U_1^2+6U_1U_2+U_2^2)(1+3U_1U_2)-4U_1U_2(U_1+U_2)(3+U_1U_2)}{(1-U_1U_2)^3}.
\]
\item[(iii)] $h_4(U_1,U_2)\le U_1^2+6U_1U_2+U_2^2$ on $[0,1]^2$.
\item[(iv)] If $A_1,\dots,A_k$ are BMS channels with $\E\theta_{A_i}^4\le y'$, then
$\E\theta^4_{A_1\star\dots\star A_k}\le k^4y'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Condition on the magnitudes $r_1=\sqrt U_1$ and $r_2=\sqrt U_2$ and take the input $+1$. The posterior means have
signs agreeing with the input with probabilities $(1+r_1)/2$ and $(1+r_2)/2$, independently. So
$\Theta=\pm(r_1+r_2)/(1+r_1r_2)$ with total probability $(1+r_1r_2)/2$ and $\Theta=\pm(r_1-r_2)/(1-r_1r_2)$ with total
probability $(1-r_1r_2)/2$, and
\[
\E[\Theta^2\mid U_1,U_2]=\frac{(r_1+r_2)^2}{2(1+r_1r_2)}+\frac{(r_1-r_2)^2}{2(1-r_1r_2)}=\frac{2(U_1+U_2)-4U_1U_2}{2(1-U_1U_2)}.
\]
The difference $h_2-(U_1+U_2-2U_1U_2)=U_1U_2(U_1+U_2-2U_1U_2)/(1-U_1U_2)$ is non-negative, and it is at most $U_1U_2(U_1+U_2)$ because this is
equivalent to $U_1U_2(U_1+U_2)\le2U_1U_2$; the same inequality gives the last bound.

(ii) Similarly
\[
\E[\Theta^4\mid U_1,U_2]=\frac{(r_1+r_2)^4}{2(1+r_1r_2)^3}+\frac{(r_1-r_2)^4}{2(1-r_1r_2)^3}.
\]
Over $(1-U_1U_2)^3$ write
$(1\mp r_1r_2)^3=(1+3U_1U_2)\mp r_1r_2(3+U_1U_2)$ and use $(r_1+r_2)^4+(r_1-r_2)^4=2(U_1^2+6U_1U_2+U_2^2)$ and
$(r_1+r_2)^4-(r_1-r_2)^4=8r_1r_2(U_1+U_2)$.

(iii) With $\Sigma=U_1+U_2$ and $\Pi=U_1U_2$ we have $U_1^2+6U_1U_2+U_2^2=\Sigma^2+4\Pi$ and
\[
h_4-(\Sigma^2+4\Pi)=\frac{\Pi \,F_\Pi(\Sigma)}{(1-\Pi)^3},\qquad F_\Pi(\Sigma):=(\Sigma^2+4\Pi)(6-3\Pi+\Pi^2)-4\Sigma(3+\Pi).
\]
For fixed $\Pi\in[0,1)$, $F_\Pi$ is a convex quadratic in $\Sigma$, since $6-3\Pi+\Pi^2>0$. The pairs in $[0,1]^2$ with
$U_1U_2=\Pi$ have $\Sigma\in[2\sqrt \Pi,1+\Pi]$, so $F_\Pi$ is maximal at an endpoint. At $\Sigma=1+\Pi$,
$F_\Pi=(\Pi-1)^3(\Pi+6)\le0$, and at $\Sigma=2\tau$ with $\tau=\sqrt \Pi$, $F_\Pi=8\tau(\tau-1)^3(\tau^2+3\tau+3)\le0$.

(iv) The function $\tanh$ is odd, and concave with $\tanh0=0$ on $[0,\infty)$, hence subadditive there; so
$|\tanh((L_1+L_2)/2)|\le|\tanh(L_1/2)|+|\tanh(L_2/2)|$ for log-likelihood ratios $L_1,L_2$. Iterating gives
$|\Theta_{A_1\star\dots\star A_k}|\le\sum_i|\Theta_{A_i}|$, and the power-mean inequality gives
$\E(\sum_i|\Theta_{A_i}|)^4\le k^3\sum_i\E \Theta_{A_i}^4\le k^4y'$.
\end{proof}

The identities in Lemmas~\ref{lem:C}, \ref{lem:K} and~\ref{lem:S} are proved above; as a check, they were also
verified by computer in exact rational arithmetic (Appendix~\ref{app:computer}).

\section{The erasure comparison}\label{sec:bec}

This section transfers Gu's comparison with erasure channels to the gauged recursion. It proves
Theorem~\ref{thm:main-tight} for $p_0\le p_t$ (Theorem~\ref{thm:A}), an explicit non-reconstruction bound below KS
for every $p_0$ (Theorem~\ref{thm:Aprime}), and robust non-reconstruction for $\kappa<1$, which is
Theorem~\ref{thm:main-robust}(a) (Proposition~\ref{prop:subcrit}). By~\eqref{eq:c1c2}, the constant $\rho$
of~\eqref{eq:rho-intro} is
\begin{equation}\label{eq:rho}
\rho=\frac{c_2}{2\lambda^2}=\frac1{1+\lambda}+\frac{8p_0^2}{\lambda^2(1-\lambda^2)},\qquad\text{and we put}\qquad
g(x):=2x(1-x)c_1+x^2c_2 .
\end{equation}
Since $1+\lambda\in[\frac23,1)$, we have $\rho>1$ for every $p_0\in[0,\frac14)$.

\begin{proposition}[Erasure bound]\label{prop:bec}
For every $p_0\in[0,\frac14)$, $d\ge0$ and BMS channel $P$ with $x=\Cchi(P)$,
\[
\BP_d(P)\lnle\BEC_{e^{-dg(x)}},\qquad\text{hence}\qquad \Cchi(\BP_d(P))\le f_d(x):=1-e^{-dg(x)},
\]
and $dg(x)=\kappa\bigl(x+(\rho-1)x^2\bigr)$.
\end{proposition}

\begin{proof}
The proof is that of~\cite[Proposition~16]{Gu2026}, applied to the gauged kernel; it uses only~\eqref{eq:cor7}
and the properties (L1) and (L2) of Section~\ref{sec:channels}.
\begin{enumerate}
\item By~\eqref{eq:cor7}, $P\lnle\BEC_{1-x}$.
\item The channel $\Sym(K)$ is the mixture, over the revealed and input-independent bit $s$, of $K$ pre-composed with
multiplication by $s$. By (L2), applied to the product $P\times P$, to pre-composition with $B_+$ and with the
multiplication, and to the mixture over $s$, we get $K_P\lnle K_{\BEC_{1-x}}$.
\item $\BEC_{1-x}$ is the mixture of $\Id$ (with probability $x$) and $0$. Each child of the clause is therefore
revealed exactly with probability $x$, independently, and $\Cchi$ is linear in mixtures with revealed index. By
Lemma~\ref{lem:C}, $\Cchi(K_{\BEC_{1-x}})=2x(1-x)C(1,0)+x^2C(1,1)=g(x)$.
\item By (L1), $\Cchi(K_P)\le g(x)$. Since $K_P$ is BMS (Lemma~\ref{lem:G}(iii)), \eqref{eq:cor7} then gives
\[
K_P\lnle\BEC_{1-\Cchi(K_P)}\degle\BEC_{1-g(x)} .
\]
\item By (L2) for the $\star$-power and the Poisson mixture,
$\BP_d(P)\lnle\E_{b}\BEC_{(1-g(x))^b}$, and this mixture of erasure channels is $\BEC_\varepsilon$ with
$\varepsilon=\E_b(1-g(x))^b=e^{-dg(x)}$. The bound on $\Cchi$ follows from (L1).
\end{enumerate}
Finally $dg(x)=2d\lambda^2x(1-x)+dc_2x^2=\kappa x-\kappa x^2+\kappa\rho x^2$.
\end{proof}

\begin{theorem}[KS tightness for $p_0\le p_t$]\label{thm:A}
Let $0\le p_0\le p_t$ and $\kappa\le1$. Then $f_d(x)<x$ for all $x\in(0,1]$. Consequently $\Cchi(\BP^k(W))\to0$ for every
BMS channel $W$; in particular reconstruction is impossible.
\end{theorem}

\begin{proof}
The argument closes when $dg(x)\le x+\frac12x^2$ on $(0,1)$, because then the logarithm inequality
$x+\frac12x^2<-\log(1-x)$ applies. By Proposition~\ref{prop:bec} and $\kappa\le1$, this holds when $\rho-1\le\frac12$, that
is, $c_2\le3\lambda^2$; this condition depends on the kernel, and for the CDC kernel we now show that it is equivalent
to $p_0\le p_t$. A direct computation gives
\begin{equation}\label{eq:c2-3lam2}
c_2-3\lambda^2=\frac{2p_0}{3(1+2p_0)(1-p_0)}\bigl[27p_0-(1-4p_0)^2(1-p_0)\bigr].
\end{equation}
The bracket equals $16p_0^3-24p_0^2+36p_0-1$, whose derivative $48p_0^2-48p_0+36$ has negative discriminant, so it is
strictly increasing; it vanishes at $p_t$. Hence $c_2\le3\lambda^2$, that is $\rho\le\frac32$, exactly on $[0,p_t]$.
For $x\in(0,1)$ and $\kappa\le1$ we get
\[
dg(x)=\kappa\bigl(x+(\rho-1)x^2\bigr)\le x+\tfrac12x^2<-\log(1-x),
\]
where the last inequality is~\cite[eq.~(98)]{Gu2026}, so $f_d(x)<x$. At $x=1$, $f_d(1)=1-e^{-dc_2}<1$. Now let
$x_k=\Cchi(\BP^k(W))$; each $\BP^k(W)$ is BMS (Lemma~\ref{lem:G}), so $x_{k+1}\le f_d(x_k)$ by
Proposition~\ref{prop:bec}. Thus $(x_k)$ is non-increasing, and its limit $L$ satisfies $L\le f_d(L)$ by continuity, which
forces $L=0$.
\end{proof}

At $p_0=0$ the kernel is the flip-symmetric NAE kernel, this is the proof of~\cite[\S5.2]{Gu2026} for $r=3$ and
$\lambda=-\frac13$, and $f_d(x)=1-e^{-x-x^2/2}$ agrees with $x$ to second order at $\kappa=1$. For small $p_0>0$,
by~\eqref{eq:c1c2}, $c_2-3\lambda^2=-6p_0\lambda^2/(1+2p_0)+16p_0^2/(1-\lambda^2)$: the gain from the decrease of $\lambda^2$ is of first
order in $p_0$, while the three-body term costs only at second order.

For $p_0>p_t$ the same bound still gives non-reconstruction somewhat below KS. Put $s_\rho:=\rho-\frac32$, which is
positive exactly when $p_0>p_t$.

\begin{theorem}[Explicit non-reconstruction bound below KS]\label{thm:Aprime}
Let $p_0\in[0,\frac14)$ and
\[
\kappa_1(p_0):=\inf_{0<x<1}\frac{-\log(1-x)}{x+(\rho-1)x^2}.
\]
If $\kappa<\kappa_1(p_0)$, then $f_d(x)<x$ on $(0,1]$, and $\Cchi(\BP^k(W))\to0$ for every BMS channel $W$. Moreover
$\kappa_1(p_0)=1$ for $p_0\le p_t$, and $\kappa_1(p_0)\ge1-\frac34s_\rho^2$ for every $p_0$.
\end{theorem}

\begin{proof}
For $x\in(0,1)$, $f_d(x)<x$ is equivalent to $\kappa(x+(\rho-1)x^2)<-\log(1-x)$, which holds when $\kappa<\kappa_1$; and
$f_d(1)<1$. The conclusion follows as in Theorem~\ref{thm:A}. The ratio tends to $1$ as $x\to0$, so $\kappa_1\le1$,
and for $\rho\le\frac32$ it is at least $1$ by~\cite[eq.~(98)]{Gu2026}. Moreover $\kappa_1\ge1/\rho>0$, since
$-\log(1-x)\ge x$ and $x+(\rho-1)x^2\le\rho x$ on $(0,1)$. For the explicit bound we may therefore assume
$0<s_\rho<2/\sqrt3$, since otherwise $1-\frac34s_\rho^2\le0<\kappa_1$ or the first part applies. Put
$b_\rho=\frac34s_\rho^2$. Using $-\log(1-x)\ge x+\frac12x^2+\frac13x^3$, it suffices that
$x+\frac12x^2+\frac13x^3\ge(1-b_\rho)(x+(s_\rho+\frac12)x^2)$, that is,
\[
\tfrac13x^2-\bigl(s_\rho-\tfrac{b_\rho}2-b_\rho s_\rho\bigr)x+b_\rho\ge0 .
\]
Its discriminant is $s_\rho^2(1-\frac38s_\rho-\frac34s_\rho^2)^2-s_\rho^2$, which is non-positive when $s_\rho^2+s_\rho/2\le\frac83$, that is,
for $0<s_\rho\le1.40201$; this covers $s_\rho<2/\sqrt3$.
\end{proof}

The explicit bound is non-vacuous only when $s_\rho<2/\sqrt3$, which requires $p_0<0.08771$. Table~\ref{tab:kappa1}
lists numerical values of $\kappa_1$, computed in floating point by minimizing over $x$; they are rounded down.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$p_0$ & $\rho$ & $\kappa_1(p_0)$ & $\kappa_1\aKS$ & $\aKS$ \\
\midrule
$0$ & $1.5000$ & $1$ & $1.5000$ & $1.5000$ \\
$0.03$ & $1.5066$ & $0.99996$ & $1.9369$ & $1.9370$ \\
$0.04$ & $1.5660$ & $0.99709$ & $2.1196$ & $2.1259$ \\
$0.05$ & $1.6664$ & $0.98440$ & $2.3071$ & $2.3438$ \\
$0.06$ & $1.8188$ & $0.95437$ & $2.4784$ & $2.5970$ \\
$0.08$ & $2.3436$ & $0.82786$ & $2.6855$ & $3.2439$ \\
$0.10$ & $3.3333$ & $0.63547$ & $2.6477$ & $4.1667$ \\
$0.12$ & $5.1628$ & $0.43563$ & $2.4166$ & $5.5473$ \\
$0.20$ & $73.393$ & $0.03327$ & $1.2477$ & $37.500$ \\
\bottomrule
\end{tabular}
\caption{The non-reconstruction bound of Theorem~\ref{thm:Aprime}: reconstruction is impossible for
$\alpha<\kappa_1\aKS$. Floating-point values; $\kappa_1$ and $\kappa_1\aKS$ are rounded down.}
\label{tab:kappa1}
\end{table}

The same bound gives robust non-reconstruction for every $\kappa<1$, with a radius that shrinks as $\kappa\uparrow1$.

\begin{proposition}[Robust non-reconstruction below KS]\label{prop:subcrit}
Let $0\le p_0<\frac14$ and $0<\kappa<1$, and put
\[
\varepsilon:=\min\Bigl(1,\ \frac{1-\kappa}{\kappa(\rho-1)}\Bigr).
\]
Then $f_d(x)<x$ on $(0,\varepsilon]$, and every BMS channel $W$ with $\Cchi(W)\le\varepsilon$ satisfies $\Cchi(\BP^k(W))\to0$.
\end{proposition}

\begin{proof}
Write $\Lambda(x)=x+(\rho-1)x^2$. Since $1-e^{-t}<t$ for $t>0$, Proposition~\ref{prop:bec} gives $f_d(x)<\kappa\Lambda(x)$ for
$x>0$. As $\rho>1$, $\kappa\Lambda(x)\le x$ if and only if $x\le(1-\kappa)/(\kappa(\rho-1))$. Hence $f_d(x)<x$ on $(0,\varepsilon]$. If
$x_k=\Cchi(\BP^k(W))\in(0,\varepsilon]$, then $x_{k+1}\le f_d(x_k)<x_k$, so the sequence stays in $[0,\varepsilon]$, is
non-increasing, and its limit $L$ satisfies $L\le f_d(L)$; thus $L=0$.
\end{proof}

At $\kappa=1$ the erasure bound is $f(x)=1-e^{-x-(\rho-1)x^2}=x+s_\rho x^2+O(x^3)$, and its second-order coefficient
$s_\rho=\rho-\frac32$ is non-positive exactly on $[0,p_t]$. For channels close to binary symmetric the true coefficient is
$c(p_0)$ (Proposition~\ref{prop:main-second}), and $s_\rho\ge c+\frac12$, because $c_2=(2\lambda^2+\kappa')/(1-\lambda^2)\ge2\lambda^2+\kappa'$
gives $\rho\ge1+a$. The comparison credits a $\star$-product of two clause messages with only part of its second-order
loss and overstates the clause term ($c_2-2\lambda^2$ in place of $\kappa'$). This is why Theorem~\ref{thm:A} stops at
$p_t$ and why Section~\ref{sec:critical} works with two moments.

\section{One-step bounds and the second-order coefficient}\label{sec:second}

This section controls one application of $\BP$ through the first two even moments of the reliability. It proves
the lower envelope that drives the converse results (Theorem~\ref{thm:L}) and Proposition~\ref{prop:main-second}.
Throughout, $P$ is a BMS channel with $x=\Cchi(P)$ and $y=\E\theta_P^4$, and $x'=\Cchi(K_P)$, $y'=\E\theta_{K_P}^4$ are
the moments of one clause message, as in~\eqref{eq:K}. For $j\ge0$ let $X_j=\Cchi(K_P^{\star j})$ and
$Y_j=\E\theta^4_{K_P^{\star j}}$, with $X_0=Y_0=0$, and write $x_{\mathrm{out}}=\Cchi(\BP(P))=\E X_b$ and
$y_{\mathrm{out}}=\E\theta^4_{\BP(P)}=\E Y_b$ for $b\sim\Pois(d)$. We write
\[
\psi(x):=2\lambda^2x+\kappa'x^2,\qquad\text{so that}\qquad 2d\,\psi(x)=2\kappa x(1+ax)
\]
and $\psi(x)\le x'$ by~\eqref{eq:K}.

\subsection{The variable step}\label{sec:variable}

\begin{lemma}[$\star$-powers]\label{lem:star-power}
\begin{enumerate}
\item[(a)] For every $j\ge0$, $X_{j+1}=(1-2x')X_j+x'+r_j$ with $0\le r_j\le Y_jx'+X_jy'$. Moreover $X_j\le jx'$ and
$Y_j\le jy'+3j(j-1)x'^2$.
\item[(b)] For every $b\ge0$,
$\bigl|X_b-bx'+b(b-1)x'^2\bigr|\le4\binom b3x'^3+b^5x'y'$. Consequently
\[
\bigl|x_{\mathrm{out}}-dx'+d^2x'^2\bigr|\le\tfrac23d^3x'^3+m_5(d)\,x'y',\qquad m_5(d):=\E b^5=d^5+10d^4+25d^3+15d^2+d.
\]
\item[(c)] If $x'\le\frac12$, then
$Z_b\le X_b\le bx'-b(b-1)x'^2+\frac53b(b-1)(b-2)x'^3+b(b-1)x'y'$ with $Z_b:=\frac12(1-(1-2x')^b)$, and
$Y_b\le by'+3b(b-1)x'^2$. Consequently
\[
\tfrac12\bigl(1-e^{-2dx'}\bigr)\le x_{\mathrm{out}}\le\varphi(x',y'):=dx'-d^2x'^2+\tfrac53d^3x'^3+d^2x'y',\qquad
y_{\mathrm{out}}\le dy'+3d^2x'^2 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $V_j$ be the squared reliability of $K_P^{\star j}$ and $U$ that of a fresh clause message, which is independent
of $V_j$. By Lemma~\ref{lem:S}(i), $X_{j+1}=\E h_2(V_j,U)=\E[V_j+U-2V_jU]+r_j$ with
$0\le r_j\le\E[V_jU(V_j+U)]=Y_jx'+X_jy'$. The bound $h_2(U_1,U_2)\le U_1+U_2$ gives $X_j\le jx'$, and Lemma~\ref{lem:S}(iii) gives
$Y_{j+1}\le Y_j+6X_jx'+y'$, hence the bound on $Y_j$ by induction.

(b) By Lemma~\ref{lem:S}(iv), $Y_j\le j^4y'$, so $0\le r_j\le(j^4+j)x'y'$, and $r_0=0$. Solving the linear recursion,
\[
X_b=Z_b+\sum_{j=1}^{b-1}r_j(1-2x')^{b-1-j},
\]
and since $|1-2x'|\le1$ the sum is at most $\sum_{j<b}(j^4+j)x'y'\le b^5x'y'$ in absolute value. For the first term, Taylor's
formula for $(1-t)^b$ at $t=2x'\in[0,2]$ with Lagrange remainder, using $|1-\tau|\le1$ on $[0,2]$, gives
$Z_b=bx'-b(b-1)x'^2+\varrho_b$ with $|\varrho_b|\le\frac{8}{12}b(b-1)(b-2)x'^3=4\binom b3x'^3$. The Poisson average uses
$\E b=d$, $\E b(b-1)=d^2$ and $\E4\binom b3=\frac23d^3$; $x'$ and $y'$ do not depend on $b$.

(c) Now $0\le1-2x'\le1$. Dropping the factors $(1-2x')^{b-1-j}\le1$ and using (a),
$X_b\le Z_b+\sum_{j<b}r_j$ with $r_j\le2jx'y'+3j(j-1)x'^3$, so $\sum_{j<b}r_j\le b(b-1)x'y'+b(b-1)(b-2)x'^3$. The Bonferroni
inequalities $1-bt+\binom b2t^2-\binom b3t^3\le(1-t)^b\le1-bt+\binom b2t^2$ for $t=2x'\in[0,1]$ give
$bx'-b(b-1)x'^2\le Z_b\le bx'-b(b-1)x'^2+\frac23b(b-1)(b-2)x'^3$. Since $r_j\ge0$, induction gives $X_b\ge Z_b$. The
bound on $Y_b$ is (a). The Poisson averages use $\E b(b-1)(b-2)=d^3$ and $\E(1-2x')^b=e^{-2dx'}$.
\end{proof}

The map $\varphi$ is increasing in both arguments: $\partial\varphi/\partial y'=d^2x'\ge0$, and
$\partial\varphi/\partial x'=d-2d^2x'+5d^3x'^2+d^2y'>0$ because the quadratic $5d^3z^2-2d^2z+d$ has discriminant $-16d^4<0$.

\subsection{The lower envelope}\label{sec:envelope}

The lower bound needs no hypothesis on the shape of $P$, because both second-order remainders, in the clause step
(Lemma~\ref{lem:K}(i)) and in the $\star$-product (Lemma~\ref{lem:S}(i)), are non-negative.

\begin{theorem}[Lower envelope]\label{thm:L}
For every $p_0\in[0,\frac14)$, every $d>0$ and every BMS channel $P$ with $x=\Cchi(P)$,
\[
\Cchi(\BP_d(P))\ge\ell_\kappa(x):=\tfrac12\Bigl(1-\exp\bigl(-2d\min(\psi(x),\tfrac12)\bigr)\Bigr).
\]
If $\psi(x)\le\frac12$, then $\ell_\kappa(x)=\frac12\bigl(1-e^{-2\kappa x(1+ax)}\bigr)$. The function $\ell_\kappa$ is
non-decreasing in $x$ and in $\kappa$ (at fixed $p_0$), and $\ell_1(x)=x+c(p_0)x^2+O(x^3)$ as $x\to0$.
\end{theorem}

\begin{proof}
By~\eqref{eq:K}, $x'\ge\psi(x)$. If $x'\le\frac12$, Lemma~\ref{lem:star-power}(c) gives
$\Cchi(\BP(P))\ge\frac12(1-e^{-2dx'})$. If $x'>\frac12$, post-compose every clause message with an independent binary
symmetric channel that multiplies its reliability by $(2x')^{-1/2}$. This is a degradation, the messages stay BMS,
and their $\chi^2$-capacity becomes exactly $\frac12$; degradation is preserved by $\star$-products and mixtures, so
$\Cchi(\BP(P))\ge\frac12(1-e^{-d})$ by the first case. In both cases
$\Cchi(\BP(P))\ge\frac12(1-\exp(-2d\min(x',\frac12)))$, which is non-decreasing in $x'$, so we may replace $x'$ by
$\psi(x)$. Monotonicity in $x$ and $\kappa=2d\lambda^2$ is clear. Finally, with $w=2x(1+ax)$, the inequalities
$\frac w2-\frac{w^2}4\le\frac12(1-e^{-w})\le\frac w2-\frac{w^2}4+\frac{w^3}{12}$ give $\ell_1(x)=x+(a-1)x^2+O(x^3)$.
\end{proof}

At $\kappa=1$ the lower inequality used in the proof gives, whenever $\psi(x)\le\frac12$,
\begin{equation}\label{eq:ell1-lower}
\ell_1(x)-x\ge x(1+ax)-x^2(1+ax)^2-x=x^2\bigl(c-2ax-a^2x^2\bigr).
\end{equation}

\subsection{The second-order coefficient}\label{sec:coefficient}

\begin{proof}[Proof of Proposition~\ref{prop:main-second}]
Let $\kappa=1$, so $d=\dKS=1/(2\lambda^2)$. Part (a) is~\eqref{eq:ell1-lower} combined with Theorem~\ref{thm:L}.

For (b), assume $y\le\Lambda x^2$; all constants below depend only on $p_0$ and $\Lambda$. Write $x'=\xi+R$ with
$\xi=\psi(x)$. By~\eqref{eq:K}, $0\le R\le2C_xxy\le2C_x\Lambda x^3$, $x'\le(2\lambda^2+\kappa'+2C_x\Lambda)x=:c'x$ and
$y'\le(2\lambda^4\Lambda+6\lambda^4+2C_D\Lambda)x^2=:C_1x^2$, using $x\le1$. By Lemma~\ref{lem:star-power}(b),
\[
x_{\mathrm{out}}\le dx'-d^2x'^2+\tfrac23d^3c'^3x^3+m_5(d)c'C_1x^3 .
\]
Now $dx'-d^2x'^2\le d\xi-d^2\xi^2+dR$, and at $d=\dKS$ we have $d\xi=x+ax^2$, so
$d\xi-d^2\xi^2=x+ax^2-(x+ax^2)^2\le x+(a-1)x^2$. Hence $x_{\mathrm{out}}\le x+cx^2+Cx^3$. For the lower bound, if
$\psi(x)\le\frac12$ then (a) gives $x_{\mathrm{out}}\ge x+cx^2-(2a+a^2)x^3$. If $\psi(x)>\frac12$, then
$x>x_1:=1/(2(2\lambda^2+\kappa'))$, and $x+cx^2-Cx^3\le0\le x_{\mathrm{out}}$ as soon as $C\ge(1+|c|)/x_1^2$.
\end{proof}

At $p_0=0$, $c(0)=-\frac23$, which is the coefficient of~\cite[eq.~(47)]{GuPandey2024} for $r=3$, $\lambda=-\frac13$ and
$2d\lambda^2=1$. The fourth-moment hypothesis is needed in (b): for an erasure channel $\BEC_{1-x}$ we have $y=x$, and
the one-step map $x\mapsto\Cchi(\BP(\BEC_{1-x}))$ has a different second-order coefficient. In floating-point
evaluations this coefficient is positive for $p_0>0.0661$, which indicates that for those $p_0$ the inequality
$\Cchi(\BP(P))\le\Cchi(P)$ fails for some BMS channels at KS. This is why Section~\ref{sec:critical} works with channels
whose fourth moment is controlled.

\begin{remark}[Log-concavity and the power-law planting]\label{rem:logconcave}
By~\eqref{eq:c}, $c(p_0)<0$ if and only if $p_1^2>p_0p_2$, that is, the weights $w_j$ of a pattern with $j$ true literals
($w_3=p_0$, $w_2=p_1$, $w_1=p_2$) are strictly log-concave. Equality $w_2^2=w_1w_3$ means $w_j\propto\omega^j$, so $Q$ is the
law of three independent literals, each true with probability $\omega/(1+\omega)$, conditioned on not all being false.
The zero-field condition $w_1=w_2+w_3$ then reads $\omega^2+\omega=1$, so $\omega=(\sqrt5-1)/2$, which solves
$1=(1+\omega)^2(1-\omega)$, the equation defining $\gamma^*$ for clauses of size $3$ in~\cite[eq.~(17)]{KMZ2014}; and
$p_0:p_1:p_2=1:\varphi_{\mathrm g}:\varphi_{\mathrm g}^2$ with $\varphi_{\mathrm g}=(1+\sqrt5)/2$, $p_0=\ptc$ and
$p_1=(\sqrt5-2)/2=0.1180340$. This is the power-law reweighting of~\cite[eq.~(7)]{KMZ2014} at its parameter $\gamma^*$, and it
is the point where their numerics place the tricritical point, $p_1=0.118(3)$~\cite[p.~12]{KMZ2014}.
\end{remark}

\section{Robust non-reconstruction at KS for \texorpdfstring{$p_0<\ptc$}{p0 < ptc}}\label{sec:critical}

This section proves the case $p_0<\ptc$ of Theorem~\ref{thm:main-robust}(c) with an explicit radius
(Theorem~\ref{thm:M1}) and completes the proof of Theorem~\ref{thm:main-tight} (Corollary~\ref{cor:T}). The scheme
is that of Gu and Pandey~\cite[proof of Theorem~7, Lemmas~12--14]{GuPandey2024}: a priori one-step bounds, a fine
region of channels with controlled fourth moment on which the second-order coefficient $c<0$ forces contraction
(Lemma~\ref{lem:fine}), and an entry lemma that brings every small channel into that region
(Lemma~\ref{lem:entry}). The clause step is the CDC computation of Section~\ref{sec:gauge}, and every constant is
explicit; the inequalities between constants are verified on boxes in $p_0$ (Lemma~\ref{lem:box} and
Appendix~\ref{app:computer}).

By Lemma~\ref{lem:R}(c) it suffices to treat $d=\dKS$, so from now on $2d\lambda^2=1$. We assume
\begin{equation}\label{eq:X}
\text{(X)}\qquad c_2<\tfrac12,
\end{equation}
so that $x'\le c_2<\frac12$ for every BMS channel (Lemma~\ref{lem:C}) and Lemma~\ref{lem:star-power}(c) applies.

\subsection{One-step bounds at KS}\label{sec:onestep-ks}

Set
\[
b':=\frac{C_x}{\lambda^2}=\frac{\lambda^2+\kappa'/2}{1-\lambda^2},\qquad c_A:=\rho-1,\qquad
\mu(x):=\lambda^2+\frac{C_D}{\lambda^2}x,\qquad B_g(x):=3\lambda^2+3\bigl(1+(a+b')x\bigr)^2 .
\]
For a BMS channel $P$ with $x=\Cchi(P)$ and $y=\E\theta_P^4\le x$, put $w:=ax+b'y$ and $\tilde X:=x(1+w)$. By
Lemma~\ref{lem:star-power}(c), the monotonicity of $\varphi$ and~\eqref{eq:K}, with $d\bar x'=\tilde X$ for the upper
bound $\bar x'$ of $x'$ in~\eqref{eq:K}:
\begin{align}
x_{\mathrm{out}}&\le\tilde X-\tilde X^2+\tfrac53\tilde X^3+\tilde X\bigl(\lambda^2y+3\lambda^2x^2+(C_D/\lambda^2)xy\bigr),\label{eq:P1}\\
y_{\mathrm{out}}&\le\mu(x)\,y+\bigl[3\lambda^2+3(1+w)^2\bigr]x^2 .\label{eq:P3}
\end{align}
We also use three crude consequences, valid for every BMS channel:
\begin{equation}\label{eq:C123}
\text{(C1)}\ x_{\mathrm{out}}\le x+c_Ax^2,\qquad \text{(C2)}\ x_{\mathrm{out}}\ge x(1-x),\qquad
\text{(C3)}\ y_{\mathrm{out}}\le\mu(x)y+B_g(x)x^2 .
\end{equation}
(C1) is Proposition~\ref{prop:bec} at $\kappa=1$ with $1-e^{-t}\le t$. (C2) follows from Lemma~\ref{lem:star-power}(c):
$x_{\mathrm{out}}\ge\frac12(1-e^{-2dx'})\ge\frac12(1-e^{-2x})\ge x-x^2$, using $2dx'\ge2x(1+ax)\ge2x$. (C3) is~\eqref{eq:P3}
with $w\le(a+b')x$.

\subsection{The fine region}\label{sec:fine}

For $\Gamma>0$ and $\varepsilon\in(0,\frac12)$ let $\mathcal R(\Gamma,\varepsilon)$ be the set of BMS channels $P$ with $\Cchi(P)\le\varepsilon$
and $\E\theta_P^4\le\Gamma\,\Cchi(P)^2$. On $\mathcal R(\Gamma,\varepsilon)$ we have $w\le\bar w:=a\varepsilon+b'\Gamma\varepsilon^2$. Define
\[
E_3(\Gamma,\varepsilon):=b'\Gamma-2a+\tfrac53(1+\bar w)^3+(1+\bar w)\bigl(\lambda^2(\Gamma+3)+C_D\Gamma\varepsilon/\lambda^2\bigr),
\qquad E_3^+:=\max(E_3,0),
\]
and consider the conditions
\begin{equation}\label{eq:Inv}
\text{(Inv)}\quad \mu(\varepsilon)\Gamma+3\lambda^2+3(1+\bar w)^2\le\Gamma(1-\varepsilon)^2,\qquad\qquad
\text{(Con)}\quad c<0\ \text{ and }\ \varepsilon E_3^+(\Gamma,\varepsilon)<|c| .
\end{equation}

\begin{lemma}[Fine region]\label{lem:fine}
\begin{enumerate}
\item[(a)] If $P\in\mathcal R(\Gamma,\varepsilon)$, then $x_{\mathrm{out}}\le x+cx^2+E_3(\Gamma,\varepsilon)x^3$.
\item[(b)] If (Inv) and (Con) hold, then $\BP$ maps $\mathcal R(\Gamma,\varepsilon)$ into itself and
$x_{\mathrm{out}}\le x-\vartheta x^2$ there, with $\vartheta:=|c|-\varepsilon E_3^+(\Gamma,\varepsilon)>0$. Consequently, if
$P\in\mathcal R(\Gamma,\varepsilon)$, then $\Cchi(\BP^j(P))\le1/(1/\Cchi(P)+\vartheta j)$ for all $j\ge0$.
\item[(c)] The left side of (Inv) is non-decreasing and its right side non-increasing in $\varepsilon$, and
$E_3(\Gamma,\cdot)$ is non-decreasing. So if (Inv) holds at $(\Gamma,\hat\varepsilon)$, it holds at $(\Gamma,\varepsilon)$ for every
$\varepsilon\le\hat\varepsilon$, and $E_3(\Gamma,\varepsilon)\le E_3(\Gamma,\hat\varepsilon)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) In~\eqref{eq:P1}, $\tilde X-\tilde X^2=x+(a-1)x^2+b'xy-2wx^2-w^2x^2$. Use $w\ge ax$, so $-2wx^2\le-2ax^3$; drop
$-w^2x^2$; and use $b'xy\le b'\Gamma x^3$, $\frac53\tilde X^3\le\frac53(1+\bar w)^3x^3$, and
$\tilde X(\lambda^2y+3\lambda^2x^2+(C_D/\lambda^2)xy)\le(1+\bar w)\bigl(\lambda^2(\Gamma+3)+C_D\Gamma\varepsilon/\lambda^2\bigr)x^3$.

(b) By (a), $x_{\mathrm{out}}\le x-|c|x^2+E_3^+x^3\le x-(|c|-\varepsilon E_3^+)x^2\le x\le\varepsilon$. By~\eqref{eq:P3} with $y\le\Gamma x^2$,
$x\le\varepsilon$ and (Inv), $y_{\mathrm{out}}\le[\mu(\varepsilon)\Gamma+3\lambda^2+3(1+\bar w)^2]x^2\le\Gamma(1-\varepsilon)^2x^2$, and (C2) gives
$x_{\mathrm{out}}\ge(1-\varepsilon)x$, so $y_{\mathrm{out}}\le\Gamma x_{\mathrm{out}}^2$. For the decay, $x(1-\vartheta x)\le x/(1+\vartheta x)$
gives $1/x_{j+1}\ge1/x_j+\vartheta$.

(c) The constants $a,b',C_D$ are non-negative, so $\mu$ and $\bar w$ are non-decreasing in $\varepsilon$, while
$\Gamma(1-\varepsilon)^2$ decreases; and every $\varepsilon$-dependent term of $E_3$ has a non-negative coefficient.
\end{proof}

As $\varepsilon\to0$ the smallest $\Gamma$ satisfying (Inv) tends to $K^*:=3(1+\lambda^2)/(1-\lambda^2)$, the value of
$\E\theta^4/x^2$ to which the fourth moment relaxes under the recursion for small channels.

\subsection{Entry into the fine region}\label{sec:entry}

Fix $\eta\in(0,1)$ and $\hat\delta\in(0,\min(1/(3\eta),\frac14)]$. Put $\hat\mu:=\mu(2\hat\delta)$, assume $\hat\mu<1$, let
$\ell\in(0,\log(1/\hat\mu)]$, and set
\begin{equation}\label{eq:E12}
\bar\tau:=\hat\delta+\frac{\hat\delta\log(1/(\eta\hat\delta))}{\ell},\qquad
\text{(E1)}\ e^{2c_A\bar\tau}\le2,\qquad
\text{(E2)}\ \Gamma\ge\gamma_E:=\Bigl[\eta+\frac{B_g(2\hat\delta)e^{4c_A\bar\tau}}{1-\hat\mu}\Bigr]e^{4\bar\tau/(1-2\hat\delta)} .
\end{equation}

\begin{lemma}[Entry]\label{lem:entry}
Assume (X), $\hat\mu<1$, (E1) and (E2). Let $W$ be a BMS channel with $0<x_0:=\Cchi(W)\le\hat\delta$, let
$N:=\lceil\log(1/(\eta x_0))/\ell\rceil$, and let $x_j,y_j$ be the moments of $\BP^j(W)$. Then $x_j\le2x_0$ for $j\le N$,
$x_N\le2x_0$ and $y_N\le\Gamma x_N^2$; that is, $\BP^N(W)\in\mathcal R(\Gamma,2x_0)$.
\end{lemma}

\begin{proof}
Since $\eta x_0<1$, $N\ge1$, and $\hat\mu^N\le e^{-N\ell}\le\eta x_0$. The function $x\mapsto x\log(1/(\eta x))$ is increasing on
$(0,1/(e\eta))$ and $\hat\delta\le1/(3\eta)<1/(e\eta)$, so $x_0N\le x_0+x_0\log(1/(\eta x_0))/\ell\le\bar\tau$.

\emph{Upper bound.} If $x_i\le2x_0$ for all $i<j$, then (C1) gives $x_j\le x_0(1+2c_Ax_0)^j\le x_0e^{2c_Ax_0j}\le
x_0e^{2c_A\bar\tau}\le2x_0$ by (E1), using $c_A=\rho-1>0$. By induction, $x_j\le x_0e^{2c_A\bar\tau}\le2x_0$ for all $j\le N$.

\emph{Lower bound.} (C2) gives $x_j\ge x_0(1-2x_0)^j\ge x_0e^{-2x_0j/(1-2x_0)}\ge x_0e^{-2\bar\tau/(1-2\hat\delta)}$, using
$\log(1-z)\ge-z/(1-z)$.

\emph{Fourth moment.} Iterating (C3) with $x_j\le2\hat\delta$, the monotonicity of $\mu$ and $B_g$, and $y_0\le x_0$,
\[
y_N\le\hat\mu^Nx_0+\frac{B_g(2\hat\delta)\max_{j<N}x_j^2}{1-\hat\mu}\le x_0^2\Bigl[\eta+\frac{B_g(2\hat\delta)e^{4c_A\bar\tau}}{1-\hat\mu}\Bigr]
\le\Gamma x_0^2e^{-4\bar\tau/(1-2\hat\delta)}\le\Gamma x_N^2,
\]
by (E2) and the lower bound.
\end{proof}

The value $x_N$ may exceed $x_0$: a small erasure channel, for instance, has $\E\theta^4=\Cchi$, far from the relaxed shape
$K^*x^2$, and its $\chi^2$-capacity can increase in the first steps. The lemma bounds this transient by a factor $2$.

\subsection{The box lemma and the explicit radius}\label{sec:box}

\begin{lemma}[Box lemma]\label{lem:box}
Let $I\subset[0,\frac14)$ be a closed interval. Let $\eta\in(0,1)$, $\Gamma>0$, $\ell>0$ and
$0<\hat\delta\le\min(1/(3\eta),\frac14)$ be such that, for every $p_0\in I$, (X) holds, $\hat\mu<1$ and $\ell\le\log(1/\hat\mu)$,
(E1) and (E2) hold, and (Inv) holds at $\hat\varepsilon:=2\hat\delta$. Let $E_3^{\max}>0$ be an upper bound for $E_3(\Gamma,\hat\varepsilon)$ on $I$. Let
$\beta\in(0,1)$, let $p_0\in I$ with $c(p_0)<0$, and let
\[
0<\varepsilon\le\min\Bigl(\hat\delta,\ \frac{\beta\,|c(p_0)|}{2E_3^{\max}}\Bigr).
\]
Then for every $d\le\dKS(p_0)$ and every BMS channel $W$ with $\Cchi(W)\le\varepsilon$, $\Cchi(\BP_d^k(W))\to0$. At $d=\dKS$,
\[
\Cchi\bigl(\BP^{N+j}(W)\bigr)\le\frac{1}{1/(2\varepsilon)+j(1-\beta)|c(p_0)|}\qquad(j\ge0),\qquad N=\Bigl\lceil\frac{\log(1/(\eta x_0))}{\ell}\Bigr\rceil,
\]
where $x_0=\Cchi(W)>0$.
\end{lemma}

\begin{proof}
Let $d=\dKS$. Since $x_0\le\varepsilon\le\hat\delta$, Lemma~\ref{lem:entry} gives $\BP^N(W)\in\mathcal R(\Gamma,\varepsilon_f)$ with
$\varepsilon_f:=2\varepsilon\le\hat\varepsilon<\frac12$. By Lemma~\ref{lem:fine}(c), (Inv) holds at $\varepsilon_f$ and
$E_3^+(\Gamma,\varepsilon_f)\le E_3^{\max}$, so $\varepsilon_fE_3^+(\Gamma,\varepsilon_f)\le2\varepsilon E_3^{\max}\le\beta|c|<|c|$, which is (Con) with
$\vartheta\ge(1-\beta)|c|$. Lemma~\ref{lem:fine}(b) and $\Cchi(\BP^N(W))\le2\varepsilon$ give the bound. For $d<\dKS$ use
Lemma~\ref{lem:R}(c).
\end{proof}

The conditions of Lemma~\ref{lem:box} do not involve $c$, so a box may extend beyond $\ptc$; the hypothesis $c(p_0)<0$
is imposed pointwise. Twenty boxes cover $[0,0.073]\supset[0,\ptc]$, with the parameters of Table~\ref{tab:boxes}. On
each box, a program in exact rational interval arithmetic verifies (X), $\hat\mu<1$, $\hat\delta\le1/(3\eta)$, (E1), (E2)
and (Inv) at $\hat\varepsilon$, with $\ell$ a certified rational lower bound for $\log(1/\hat\mu)$, and outputs a rational upper
bound for $E_3(\Gamma,\hat\varepsilon)$, of which Table~\ref{tab:boxes} lists the value rounded up
(Appendix~\ref{app:computer}). All boxes have $\hat\delta\le\frac14$.

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}lrrrr@{\qquad}lrrrr@{}}
\toprule
box $I$ & $\eta$ & $\hat\delta$ & $\Gamma$ & $E_3^{\max}$ & box $I$ & $\eta$ & $\hat\delta$ & $\Gamma$ & $E_3^{\max}$\\
\midrule
$[0,0.005]$ & $3/4$ & $0.035$ & $10.36$ & $5.2855$ & $[0.050,0.055]$ & $1/2$ & $0.030$ & $9.17$ & $3.5556$\\
$[0.005,0.010]$ & $3/4$ & $0.035$ & $10.05$ & $4.9952$ & $[0.055,0.060]$ & $1/2$ & $0.025$ & $8.20$ & $3.0078$\\
$[0.010,0.015]$ & $3/4$ & $0.035$ & $9.81$ & $4.7568$ & $[0.060,0.064]$ & $1/10$ & $0.020$ & $7.62$ & $2.5149$\\
$[0.015,0.020]$ & $1/2$ & $0.035$ & $9.97$ & $4.6704$ & $[0.064,0.067]$ & $1/2$ & $0.020$ & $7.27$ & $2.2619$\\
$[0.020,0.025]$ & $1/2$ & $0.035$ & $9.86$ & $4.5095$ & $[0.067,0.069]$ & $1/4$ & $0.016$ & $6.42$ & $1.7846$\\
$[0.025,0.030]$ & $1/2$ & $0.035$ & $9.83$ & $4.3868$ & $[0.069,0.070]$ & $1/10$ & $0.013$ & $5.76$ & $1.4342$\\
$[0.030,0.035]$ & $3/4$ & $0.035$ & $9.56$ & $4.2020$ & $[0.070,0.071]$ & $1/10$ & $0.010$ & $5.17$ & $1.1764$\\
$[0.035,0.040]$ & $3/4$ & $0.035$ & $9.66$ & $4.1369$ & $[0.071,0.072]$ & $1/10$ & $0.008$ & $4.75$ & $0.9861$\\
$[0.040,0.045]$ & $3/4$ & $0.035$ & $9.85$ & $4.1029$ & $[0.072,0.0725]$ & $1/10$ & $0.005$ & $4.24$ & $0.7500$\\
$[0.045,0.050]$ & $1/4$ & $0.030$ & $9.19$ & $3.6600$ & $[0.0725,0.073]$ & $1/10$ & $0.001$ & $3.61$ & $0.5133$\\
\bottomrule
\end{tabular}
\caption{The boxes of Theorem~\ref{thm:M1}. On each box the hypotheses of Lemma~\ref{lem:box} are verified in exact
rational interval arithmetic; $E_3^{\max}$ is a certified upper bound for $E_3(\Gamma,2\hat\delta)$, rounded up.}
\label{tab:boxes}
\end{table}

\begin{theorem}[Robust non-reconstruction at KS with explicit radius; computer-assisted]\label{thm:M1}
Let $p_0\in[0,\ptc)$, let $I$ be a box of Table~\ref{tab:boxes} containing $p_0$, with parameters $(\eta,\hat\delta,\Gamma,E_3^{\max})$,
and let
\[
\varepsilon(p_0):=\min\Bigl(\hat\delta,\ \frac{|c(p_0)|}{4E_3^{\max}}\Bigr),
\]
taking the larger value when $p_0$ lies in two boxes. Then for every $d\le\dKS(p_0)$ and every BMS channel $W$ with
$\Cchi(W)\le\varepsilon(p_0)$, $\Cchi(\BP^k_d(W))\to0$. At $d=\dKS$,
\[
\Cchi\bigl(\BP^{N+j}(W)\bigr)\le\frac{1}{1/(2\varepsilon(p_0))+j|c(p_0)|/2}\qquad(j\ge0),\qquad N\le1+\frac{\log(1/(\eta x_0))}{\ell},
\]
where $x_0=\Cchi(W)>0$ and $\ell$ is the certified lower bound for $\log(1/\hat\mu)$ on $I$ used in the verification. Moreover
$\varepsilon(p_0)\ge\min(10^{-3},|c(p_0)|/22)$ on $[0,\ptc)$, and $\varepsilon$ is bounded below by a positive constant on every compact
subinterval of $[0,\ptc)$.
\end{theorem}

\begin{proof}
Apply Lemma~\ref{lem:box} with $\beta=\frac12$; its hypotheses on the boxes are verified as described above. Every box
has $\hat\delta\ge10^{-3}$ and $E_3^{\max}\le5.2855$, so $\varepsilon(p_0)\ge\min(10^{-3},|c(p_0)|/21.15)$. Finally $c$ is continuous
and negative on $[0,\ptc)$.
\end{proof}

Theorem~\ref{thm:M1} is Theorem~\ref{thm:main-robust}(c) for $p_0<\ptc$. Some values, rounded
down: $\varepsilon(0)=0.03153$, $\varepsilon(0.01)=\varepsilon(0.0283)=0.035$, $\varepsilon(0.04)=0.03392$, $\varepsilon(0.05)=0.030$,
$\varepsilon(0.06)=0.02476$, $\varepsilon(0.066)=0.01941$, $\varepsilon(0.07)=0.013$, $\varepsilon(0.072)=0.006692$,
$\varepsilon(0.0725)=0.004196$ and $\varepsilon(0.0729)=0.0006736$, where $c(0.0729)=-0.001383$.

\begin{remark}[Existence without computation]\label{rem:analytic-eps}
For each $p_0<\ptc$, some admissible parameters exist without any computation. First, (X) holds on $[0,\ptc]$: there
$\lambda\in[-\frac13,2-\sqrt5]$, so $1+\lambda\ge\frac23$ and $\lambda^2\le\frac19$, and by~\eqref{eq:c1c2}
\[
c_2=\frac{2\lambda^2}{1+\lambda}+\frac{16p_0^2}{1-\lambda^2}\le\frac13+\frac98\cdot16\,\ptc^2<\frac13+0.096<0.43<\frac12 .
\]
Next, as $\hat\delta\to0$,
$\bar\tau\to0$ and $\gamma_E\to\eta+B_g(0)/(1-\lambda^2)=\eta+K^*$. Take $\Gamma=\eta+K^*+\zeta$ with $\zeta>0$. At $\varepsilon=0$,
(Inv) reads $\Gamma(1-\lambda^2)\ge3(1+\lambda^2)$, which holds strictly, and (E1), (E2) and $\hat\mu<1$ hold strictly in the
limit. All conditions are strict inequalities between functions continuous in $(p_0,\hat\delta)$, so they hold for small
$\hat\delta>0$, locally uniformly in $p_0$. Lemma~\ref{lem:box} with $I=\{p_0\}$, $\ell=\log(1/\hat\mu)$, $\beta=\frac12$ and
any $E_3^{\max}>0$ with $E_3^{\max}\ge E_3(\Gamma,2\hat\delta)$ then gives
robust non-reconstruction at KS with some radius $\varepsilon(p_0)>0$, by hand. The boxes make the constants explicit.
\end{remark}

\subsection{KS tightness up to \texorpdfstring{$0.0321$}{0.0321}}\label{sec:corT}

From exact leaves, the erasure bound of Proposition~\ref{prop:bec} brings $\Cchi(M_k)$ into the ball of a box lemma
whenever its only fixed points are below the radius.

\begin{corollary}[KS tightness on $\lbrack0,0.0321\rbrack$; computer-assisted for $p_0>p_t$]\label{cor:T}
For every $p_0\in[0,0.0321]$ and every $\alpha$ with $\kappa\le1$, $\Cchi(M_k)\to0$; reconstruction is impossible.
\end{corollary}

\begin{proof}
For $p_0\le p_t$ this is Theorem~\ref{thm:A}. Let $p_0\in[0.0283,0.0321]$ and $d=\dKS$, and let
$f(x)=1-\exp(-x-(\rho-1)x^2)$, which is continuous and increasing with $f(1)<1$. By Proposition~\ref{prop:bec} and
induction, $\Cchi(M_k)\le f^k(1)$, and $f^k(1)$ decreases to the largest fixed point of $f$ in $[0,1]$. With $s_\rho=\rho-\frac32$
and $-\log(1-x)=\sum_jx^j/j$, for $x\in(0,1)$,
\[
f(x)<x\iff s_\rho<\sum_{j\ge1}\frac{x^j}{j+2},
\]
and the right side is increasing and at least $x/3+x^2/4$. Hence, if $s_\rho<e'/3+e'^2/4$ for some $e'\in(0,1)$, then $f(x)<x$ on
$[e',1]$, all fixed points of $f$ lie below $e'$, and $\Cchi(M_k)<\varepsilon$ for some $k$ whenever $e'<\varepsilon$. We cover
$[0.0283,0.0321]$ by $38$ boxes of width $10^{-4}$. On each box we use Lemma~\ref{lem:box} with $\eta=\frac12$,
$\hat\delta=13/250$, $\Gamma\in[13.58,13.65]$ (depending on the box), $\beta=\frac{99}{100}$ and
\[
\varepsilon_{\mathrm{box}}=\min\Bigl(\hat\delta,\ \frac{\beta c_{\min}}{2E_3^{\max}}\Bigr),
\]
where $c_{\min}=1-a_{\mathrm{hi}}$ is a certified lower bound for $|c|$ on the box and $E_3^{\max}\in[5.79,5.87]$. A
program in exact rational interval arithmetic verifies the hypotheses of Lemma~\ref{lem:box} and the inequality
$s_\rho<e'/3+e'^2/4$ with $e'=\frac{999}{1000}\varepsilon_{\mathrm{box}}$, using a certified upper bound for $s_\rho$ on the box. On every box
$\varepsilon_{\mathrm{box}}=\hat\delta=0.052$. Then $W=M_k$ satisfies $\Cchi(W)\le\varepsilon_{\mathrm{box}}$ for some $k$, and Lemma~\ref{lem:box}
gives $\Cchi(M_{k+j})=\Cchi(\BP^j(M_k))\to0$. For $d<\dKS$ use Lemma~\ref{lem:R}(c) with $W=\Id$.
\end{proof}

Theorem~\ref{thm:main-tight} follows from Theorem~\ref{thm:A}, Corollary~\ref{cor:T} and Corollary~\ref{cor:R3} (for
$\kappa>1$). The check first fails on the box $[0.0321,0.0322]$. In floating-point evaluations, with the radius $0.052$
fixed and the pointwise value of $s_\rho$, the method reaches $p_0\approx0.03247$, and with the radius of
Theorem~\ref{thm:M1} in place of $\varepsilon_{\mathrm{box}}$ it would reach only $p_0\approx0.0312$; this is why
Lemma~\ref{lem:box} is stated with a general margin $\beta$.
The erasure bound is lossy at second order (Section~\ref{sec:bec}), so this route cannot reach $\ptc$; see
Section~\ref{sec:discussion}.

\section{Reconstruction from the lower envelope}\label{sec:converse}

This section derives reconstruction statements from the lower envelope of Theorem~\ref{thm:L}: robust reconstruction
at KS for $p_0>\ptc$ (Theorem~\ref{thm:R1}), reconstruction below KS for $p_0>\ptc$, which is
Theorem~\ref{thm:main-nontight} (Theorem~\ref{thm:R2}), and robust reconstruction above KS for every $p_0$
(Corollary~\ref{cor:R3}). All arguments compare the sequence $x_k=\Cchi(\BP^k(W))$ with the iterates of the
non-decreasing map $\ell_\kappa$: by Theorem~\ref{thm:L} and induction, $x_k\ge\ell_\kappa^k(x_0)$.

\begin{theorem}[Robust reconstruction at KS for $p_0>\ptc$]\label{thm:R1}
Let $\ptc<p_0<\frac14$, $\kappa=1$ and $x_s:=(\sqrt a-1)/a>0$. Then $\ell_1(x)>x$ on $(0,x_s)$, and the smallest positive
fixed point $x_f$ of $\ell_1$ satisfies $x_f\ge x_s$. Every BMS channel $W$ with $x_0=\Cchi(W)>0$ satisfies
\[
\inf_k\Cchi(\BP^k(W))\ge\min(x_0,x_f),\qquad \liminf_k\Cchi(\BP^k(W))\ge x_f .
\]
In particular reconstruction is possible at $\kappa=1$.
\end{theorem}

\begin{proof}
Here $c>0$, so $a>1$. For $x\in(0,x_s)$ we have $1+ax<\sqrt a$, so $\psi(x)=2\lambda^2x(1+ax)<2\lambda^2(\sqrt a-1)/\sqrt a<2\lambda^2\le\frac29$,
and~\eqref{eq:ell1-lower} applies: $\ell_1(x)-x\ge x^2(c-2ax-a^2x^2)$, which is positive because $(1+ax)^2<a=1+c$. Since $\ell_1$
is continuous with $\ell_1(1)\le\frac12$, the smallest positive fixed point $x_f$ exists and $x_f\ge x_s$, and $\ell_1>\mathrm{id}$
on $(0,x_f)$. If $x_0<x_f$, the iterates $\ell_1^k(x_0)$ increase and stay below $\ell_1(x_f)=x_f$, so they converge to a fixed
point in $(x_0,x_f]$, which is $x_f$. If $x_0\ge x_f$, then $\ell_1^k(x_0)\ge\ell_1^k(x_f)=x_f$. With $x_k\ge\ell_1^k(x_0)$ this
gives both bounds. For $W=\Id$, $\Cchi(M_k)\ge x_f>0$.
\end{proof}

\begin{theorem}[KS is not tight for $p_0>\ptc$]\label{thm:R2}
Let $\ptc<p_0<\frac14$ and
\[
h(x)=(1+ax)\bigl(1-x(1+ax)\bigr)=1+cx-2ax^2-a^2x^3 .
\]
Then $h$ attains its maximum over $[0,\infty)$ at
\[
x^*=\frac{\sqrt{16+12c}-4}{6a}\in(0,x_s),
\]
and $T(p_0)=1/h(x^*)<1$. For every $\kappa\ge T(p_0)$, $\Cchi(M_k)\ge x^*$ for all $k$, so
reconstruction is possible. More generally, if $x_0>0$ and $t>0$ satisfy $\psi(x_0)\le\frac12$ and $\ell_t(x_0)\ge x_0$, then
$\Cchi(M_k)\ge x_0$ for all $k$ and every $\kappa\ge t$. As $p_0\downarrow\ptc$, $T(p_0)=1-c^2/(8a)+O(c^3)$.
\end{theorem}

\begin{proof}
Since $h(x)-1=x(c-2ax-a^2x^2)$, we have $h>1$ exactly on $(0,x_s)$, where $\psi\le\frac29$ as in the previous proof. The
cubic $h$ has $h'(x)=c-4ax-3a^2x^2$, whose positive root is $x^*$; $h$ increases on $[0,x^*]$ and decreases afterwards,
and $h(x^*)>1$, so $x^*\in(0,x_s)$. For $t\le1$ and $\psi(x)\le\frac12$, the inequality
$\frac12(1-e^{-w})\ge\frac w2-\frac{w^2}4$ with $w=2tx(1+ax)$ and $t^2\le t$ give
\[
\ell_t(x)\ge tx(1+ax)-t^2x^2(1+ax)^2\ge t\,x\,h(x).
\]
With $t_0=1/h(x^*)$ this gives $\ell_{t_0}(x^*)\ge x^*$. For the general statement, let $\kappa\ge t$. Since $\ell_\kappa$ is
non-decreasing in $\kappa$, $\ell_\kappa(x_0)\ge\ell_t(x_0)\ge x_0$, hence $\ell_\kappa^k(x_0)\ge x_0$ for all $k$ by induction, and
$\Cchi(M_k)\ge\ell_\kappa^k(1)\ge\ell_\kappa^k(x_0)\ge x_0$, because $\Cchi(M_0)=1$ and $\ell_\kappa$ is non-decreasing. As $c\downarrow0$,
$x^*=c/(4a)+O(c^2)$ and $h(x^*)=1+c^2/(8a)+O(c^3)$.
\end{proof}

The general statement turns any rational pair $(x_0,t)$ into a certificate. Since $e^{-w}\le1-w+\frac{w^2}2-\frac{w^3}6+\frac{w^4}{24}$
for $w\ge0$,
\[
\ell_t(x_0)\ge q_4\bigl(2tx_0(1+ax_0)\bigr),\qquad q_4(w):=\tfrac w2-\tfrac{w^2}4+\tfrac{w^3}{12}-\tfrac{w^4}{48},
\]
when $\psi(x_0)\le\frac12$. For rational $p_0$, the inequalities $\psi(x_0)\le\frac12$ and $q_4(2tx_0(1+ax_0))\ge x_0$ are checked
exactly in rational arithmetic, and then reconstruction holds for every $\kappa\ge t$. The smallest such $t$ found on a grid
is the value $T_4$ in Table~\ref{tab:converse}. These certificates are computer-assisted proofs (Appendix~\ref{app:computer}).

\begin{table}[!htb]
\centering
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$p_0$ & $c(p_0)$ & $x_s$ & $T(p_0)$ & $T_4$ (certificate) & $\kappa_1(p_0)$ \\
\midrule
$0.0735$ & $0.015698$ & $0.007697$ & $0.999970$ & $0.999954466$ & -- \\
$0.074$ & $0.030186$ & $0.014541$ & $0.999890$ & $0.999833891$ & -- \\
$0.075$ & $0.059864$ & $0.027830$ & $0.999581$ & $0.999364177$ & $0.86755$ \\
$0.08$ & $0.223206$ & $0.086646$ & $0.995068$ & $0.992335703$ & $0.82786$ \\
$0.09$ & $0.637161$ & $0.170732$ & $0.971924$ & $0.954566281$ & $0.73640$ \\
$0.10$ & $1.200000$ & $0.219654$ & $0.932445$ & $0.887595539$ & $0.63547$ \\
$0.12$ & $3.007653$ & $0.249999$ & $0.819365$ & $0.694400325$ & $0.43563$ \\
$0.15$ & $9.258333$ & $0.214738$ & $0.612030$ & $0.379645038$ & $0.20649$ \\
$0.20$ & $71.06667$ & $0.103920$ & $0.275896$ & $0.067964901$ & $0.03327$ \\
$0.24$ & $2591.013$ & $0.019256$ & $0.050168$ & $0.001969119$ & $0.00094$ \\
\bottomrule
\end{tabular}
\caption{Bounds on $\kappa_{\mathrm{rec}}=\alpha_{\mathrm{rec}}/\aKS$ for $p_0>\ptc$. Reconstruction holds for $\kappa\ge T(p_0)$
(Theorem~\ref{thm:R2}) and for $\kappa\ge T_4$ (exact rational certificate), and fails for $\kappa<\kappa_1(p_0)$
(Theorem~\ref{thm:Aprime}). The values of $c$, $x_s$ and $T$ are floating-point evaluations of their closed forms, and
$\kappa_1$, an infimum, is evaluated by floating-point minimization; $T$ is rounded up, $x_s$ and $\kappa_1$ down. A dash means
that $\kappa_1$ was not evaluated at that point. The certificates $T_4$ are exact rationals.}
\label{tab:converse}
\end{table}

Thus, for example, $\kappa_{\mathrm{rec}}(0.10)\le0.88760$ and $\kappa_{\mathrm{rec}}(0.20)\le0.06797$ by exact certificates, while
$\kappa_{\mathrm{rec}}\ge\kappa_1$ by Theorem~\ref{thm:Aprime}, and floating-point minimization gives $\kappa_1(0.10)\approx0.63547$ and
$\kappa_1(0.20)\approx0.03327$. As
$p_0\to\frac14$, $T(p_0)\to0$, but the density bound $T(p_0)\aKS(p_0)$ diverges (it is about $10.3$ at $p_0=0.20$ and $47$ at $p_0=0.24$); near the parity point
Theorem~\ref{thm:B} gives a bounded density instead.

\begin{corollary}[Robust reconstruction above KS]\label{cor:R3}
Let $p_0\in[0,\frac14)$ and $\kappa>1$. There is $x_\kappa>0$ such that $\ell_\kappa(x)>x$ on $(0,x_\kappa)$, and every BMS channel $W$ with
$\Cchi(W)>0$ satisfies $\inf_k\Cchi(\BP^k(W))\ge\min(\Cchi(W),x_\kappa)>0$. In particular reconstruction is possible.
\end{corollary}

\begin{proof}
For $\psi(x)\le\frac12$, as above, $\ell_\kappa(x)\ge\kappa x(1+ax)-\kappa^2x^2(1+ax)^2$, so
$\ell_\kappa(x)-x\ge x\bigl[(\kappa-1)+\kappa ax-\kappa^2x(1+ax)^2\bigr]>0$ for small $x>0$. Let $x_\kappa$ be the supremum of the $x\le1$ with
$\ell_\kappa>\mathrm{id}$ on $(0,x)$. Since $\ell_\kappa\le\frac12$, $x_\kappa<1$ is the smallest positive fixed point of $\ell_\kappa$, and the
argument of Theorem~\ref{thm:R1} applies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-robust}]
Part (a) is Proposition~\ref{prop:subcrit}, part (b) is Corollary~\ref{cor:R3}, and part (c) is Theorem~\ref{thm:M1} for $p_0<\ptc$
and Theorem~\ref{thm:R1} for $p_0>\ptc$. For $p_0\le p_t$ Theorem~\ref{thm:A} gives (c) with $\varepsilon=1$.
\end{proof}

On $[0,\frac14)\setminus\{\ptc\}$ robust reconstruction therefore holds at the KS point if and only if $p_0>\ptc$. This
does not decide reconstruction from exact leaves at KS for $p_0<\ptc$: Theorem~\ref{thm:M1} only shows that small
channels lose the root information, and a nontrivial fixed point of $\BP$ with larger $\chi^2$-capacity is not excluded. The
lower envelope cannot decide it either.

\begin{remark}[The envelope is silent for $p_0\le\ptc$]\label{rem:envelope-silent}
For $p_0\le\ptc$ and $\kappa\le1$ we have $\ell_\kappa(x)<x$ on $(0,1]$. Indeed $a\le1$, so for $x<\frac12$,
$2x(1+ax)\le2x+2x^2<-\log(1-2x)$, which gives $\ell_1(x)\le\frac12(1-e^{-2x(1+ax)})<x$; for $x\ge\frac12$, $\ell_1(x)<\frac12\le x$; and
$\ell_\kappa\le\ell_1$. So Theorem~\ref{thm:L} never conflicts with Theorems~\ref{thm:A} and~\ref{thm:M1} or Corollary~\ref{cor:T}.
\end{remark}

\section{Reconstruction below KS near the parity point}\label{sec:parity}

Near $p_0=\frac14$ the planting is close to planted 3-XOR-SAT, and the product of the literal signs of a clause carries the
parity of the planted values with little noise. This section proves Theorem~\ref{thm:main-parity} with a recursive
majority of such parity votes, in the spirit of the recursive estimators of Mossel~\cite{Mossel2001}. Let
\[
\nu:=\Pp(t_1t_2t_3=-1)=3p_1=\frac{1-4p_0}{2}\in(0,\tfrac12],
\]
so that $\kappa=6\alpha\lambda^2=\frac83\alpha\nu^2$, and let $d=3\alpha$.

\paragraph{Reduction to all-plus values.}
The law of the data is invariant under the transformation that flips the planted value of one variable together with
its literal signs in all clauses containing it, by~\eqref{eq:clause-law}. The estimator below is equivariant under these
transformations, so its probability of error does not depend on the planted values, and we compute it when all
planted values are $+1$; then the literal signs of a clause are its truth pattern.

\paragraph{The estimator.}
Fix the depth $L$. The variables at depth $L$ are \emph{determined}, with estimate $\hat x_v=x_v$. A variable $v$ above
depth $L$ is determined if the set $S(v)$ of its child clauses whose two children are both determined is non-empty; then
\[
\hat x_v:=\mathrm{Maj}_{j\in S(v)}\ q^j_vq^j_bq^j_c\,\hat x_b\hat x_c,
\]
where $b,c$ are the children of clause $j$ and $q^j$ its literal signs, and ties are broken by an independent fair coin.
An undetermined root receives a fair coin. With all values $+1$, the vote of clause $j$ is $t^j_1t^j_2t^j_3\,\hat x_b\hat x_c$.

\paragraph{The recursion.}
Let $\pi_k$ be the probability that a variable at height $k$ above the leaves is determined, and $e_k$ the probability that
its estimate is wrong given that it is determined. Then $\pi_0=1$, $e_0=0$, and by Poisson thinning $|S(v)|\sim\Pois(d\pi_k^2)$,
so $\pi_{k+1}=1-e^{-d\pi_k^2}$. Votes of distinct clauses in $S(v)$ are independent, because the clause patterns and the
disjoint subtrees are independent. A vote is wrong if and only if an odd number of the independent events
$\{t_1t_2t_3=-1\}$, $\{\hat x_b\text{ wrong}\}$, $\{\hat x_c\text{ wrong}\}$ occur, so it is wrong with probability
\[
v(e_k):=\tfrac12\bigl[1-(1-2\nu)(1-2e_k)^2\bigr].
\]
Hence $e_{k+1}=\Phi_{\mu_k}(e_k)$ with $\mu_k:=d\pi_k^2$, where $\Phi_\mu(e):=\E[\mathrm{maj}(N,v(e))\mid N\ge1]$ for $N\sim\Pois(\mu)$
and $\mathrm{maj}(N,v)$ is the probability that the majority of $N$ independent votes, each wrong with probability $v$, is wrong
(ties broken by a fair coin). The root estimate is correct with probability $\frac12+\pi_L(\frac12-e_L)$.

\begin{theorem}[Majority of parity votes]\label{thm:B}
Let $\mu_c\approx2.512862$ be the unique positive root of $2\mu+\mu^2=e^\mu-1$, and
$\alpha_1:=\mu_c/(3(1-e^{-\mu_c})^2)\approx0.991860$. For every $\alpha>\alpha_1$ there is $\nu_0(\alpha)>0$ such that, for all
$\nu\in(0,\nu_0(\alpha))$, the estimator above is correct with probability at least $\frac12+c'$ for every $L$, for some
$c'=c'(\alpha,\nu)>0$. In particular reconstruction is possible, and since $\kappa=\frac83\alpha\nu^2\to0$ as $\nu\to0$, this
includes parameters with $\kappa<1$.
\end{theorem}

\begin{proof}
\emph{Step 1: the determined fraction.} The sequence $(\pi_k)$ decreases to the largest fixed point $\pi^*$ of $\pi=1-e^{-d\pi^2}$.
Writing $\mu=d\pi^2$, fixed points with $\pi>0$ correspond to roots of $d=G(\mu):=\mu/(1-e^{-\mu})^2$. The derivative $G'(\mu)$ has
the sign of $e^\mu-1-2\mu$, which is negative on $(0,\mu_0)$ and positive on $(\mu_0,\infty)$, where $e^{\mu_0}=1+2\mu_0$; so $G$
decreases and then increases, with minimum $G(\mu_0)=(1+2\mu_0)^2/(4\mu_0)\approx2.4554$. The defining equation of $\mu_c$ gives
$e^{\mu_c}-1-2\mu_c=\mu_c^2>0$, so $\mu_c>\mu_0$. For $\alpha>\alpha_1$ we have $d>G(\mu_c)\ge G(\mu_0)$, so $\pi^*>0$, and
$\mu^*:=d\pi^{*2}$ is the largest root of $G(\mu)=d$, which lies on the increasing branch. Hence $\mu^*>\mu_c$ if and only if
$d>G(\mu_c)$, that is, $\alpha>\alpha_1$. Moreover $\mu_k\in[\mu^*,d]$ for all $k$.

\emph{Step 2: the noiseless map.} For each $\mu$, $\Phi_\mu$ is continuous and non-decreasing in $e\in[0,\frac12]$, because
$\mathrm{maj}(N,v)$ is non-decreasing in $v\le\frac12$ and $v(e)$ is non-decreasing in $e\le\frac12$. At $\nu=0$, $v(e)=2e-2e^2$,
and $\mathrm{maj}(1,v)=\mathrm{maj}(2,v)=v$. For $N\ge3$ the majority is wrong only if at least two votes are wrong, so
$\mathrm{maj}(N,v)\le\binom N2v^2$, and $\E\binom N2=\mu^2/2$. Hence
\[
\Phi^{(\nu=0)}_\mu(e)=2A(\mu)e+R,\qquad A(\mu):=\frac{\Pp(N=1)+\Pp(N=2)}{\Pp(N\ge1)}=\frac{\mu+\mu^2/2}{e^\mu-1},
\]
with $|R|\le Ce^2$ uniformly for $\mu\in[\mu^*,d]$.

\emph{Step 3: the contraction factor.} The function $A$ is strictly decreasing on $(0,\infty)$: the derivative of $2A$ has
the sign of $g(\mu):=e^\mu(2-\mu^2)-2-2\mu$, and $g(0)=g'(0)=0$, $g''(\mu)=-e^\mu(\mu^2+4\mu)<0$ for $\mu>0$, so $g<0$. Therefore
$\sup_{\mu\in[\mu^*,d]}2A(\mu)=2A(\mu^*)$, which is less than $1$ if and only if $\mu^*>\mu_c$, the root of $2A=1$.

\emph{Step 4: small noise.} Choose $e_1\in(0,\frac12)$ with $\sup_{\mu\in[\mu^*,d]}\Phi^{(0)}_\mu(e_1)\le\frac12(1+2A(\mu^*))e_1<e_1$. The map
$(\mu,\nu,e)\mapsto\Phi^{(\nu)}_\mu(e)$ is jointly continuous on the compact set $[\mu^*,d]\times[0,\frac12]\times[0,\frac12]$, so there is
$\nu_0>0$ with $\Phi^{(\nu)}_\mu(e_1)\le e_1$ for all $\mu\in[\mu^*,d]$ and $\nu\le\nu_0$.

\emph{Step 5: conclusion.} By monotonicity, $[0,e_1]$ is invariant under every $\Phi_\mu$ with $\mu\in[\mu^*,d]$. Since $e_0=0$,
$e_k\le e_1$ for all $k$, and the root estimate is correct with probability at least $\frac12+\pi^*(\frac12-e_1)$ for every $L$.
For a uniform binary root, the best success probability is $\frac12(1+\E|\Theta|)$, where $\Theta$ is the posterior mean, so
$\E|\Theta|\ge2\pi^*(\frac12-e_1)$ and $\Cchi(M_L)=\E \Theta^2\ge(\E|\Theta|)^2$ is bounded away from $0$.
\end{proof}

The estimator uses only the parities of the clause signs. By Lemma~\ref{lem:R}, reconstruction at $\alpha$ implies
reconstruction at every larger density, so Theorem~\ref{thm:B} gives $\alpha_{\mathrm{rec}}(p_0)\le\alpha$ for all $p_0$ close
enough to $\frac14$, for every $\alpha>\alpha_1$, while $\aKS(p_0)\to\infty$.

Iterating the exact recursion in floating point gives the illustrative values in Table~\ref{tab:parity}; they are not
certified. In the same computations $\nu_0(\alpha)$ is tiny just above $\alpha_1$ (about $10^{-7}$ at $\alpha=0.993$ and
$10^{-3}$ at $\alpha=1.05$), and for $G(\mu_0)/3<\alpha<\alpha_1$, where $\pi^*>0$ but $\mu^*<\mu_c$, the estimator failed at
every $\nu\ge10^{-4}$ tried, which suggests that $\alpha_1$ is the exact threshold of this particular estimator.

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}rll@{}}
\toprule
$\alpha$ & the estimator reconstructs (numerically) for & $\kappa>1$ requires \\
\midrule
$2.0$ & $p_0>0.1982$ & $p_0<0.0335$ \\
$3.0$ & $p_0>0.1635$ & $p_0<0.0732$ \\
$4.3$ & $p_0>0.1372$ & $p_0<0.1023$ \\
$6.0$ & $p_0>0.1165$ & $p_0<0.125$ \\
\bottomrule
\end{tabular}
\caption{Numerical illustration of Theorem~\ref{thm:B}: the range of $p_0$ in which the error recursion of the majority
estimator stays bounded away from $\frac12$, from floating-point iteration, and the range above KS.}
\label{tab:parity}
\end{table}

\section{Numerical evidence and open problems}\label{sec:discussion}

The proved statements leave the window $(0.0321,\ptc]$ open for reconstruction from exact leaves, and the point $\ptc$ open
for robust reconstruction. This section records what floating-point computations suggest there, labelled as such, and
the problems that remain. None of the numbers in Section~\ref{sec:numerics} is used in a proof.

\subsection{Numerical evidence}\label{sec:numerics}

\paragraph{Population dynamics.}
We iterated the exact BP recursion of Lemma~\ref{lem:G} from exact leaves with a population of messages (sizes $5\cdot10^4$
to $3\cdot10^5$, up to $1000$ generations). The \emph{overlap} below is the population estimate of $\Cchi(M_k)$, the mean of
the root posterior means when all planted values are $+1$. For $p_0\in\{0,0.03,0.06\}$ the overlap decays at $\kappa=0.97$ and
$\kappa=0.99$, decays at $\kappa=1$ at a rate consistent with $1/(|c|k)$ within a factor $1.5$, and settles slightly above KS
($\kappa=1.03$) at a small value close to $(\kappa-1)/|c|$, as Proposition~\ref{prop:main-second} suggests for a continuous
transition; $p_0=0.07$ behaves in the same way at $\kappa\in\{0.99,1\}$. For
$p_0\in\{0.075,0.08,0.10,0.12\}$ the transition is strongly discontinuous, with the overlap jumping to about $0.5$--$0.75$, at
$\kappa_{\mathrm{rec}}\in[0.9773,0.9781]$, $[0.9344,0.9352]$, $[0.7094,0.7125]$ and $[0.4875,0.4914]$ respectively. These
values lie inside the brackets $[\kappa_1,T_4]$ of Table~\ref{tab:converse} where both are available; there the right end is
an exact certificate, and the left end is the bound of Theorem~\ref{thm:Aprime} evaluated by floating-point minimization. At $p_0=0.072$
the runs at $\kappa=1$ show a long plateau and are inconclusive at this resolution.

\paragraph{Floating-point sub-fixed points.}
Let $W$ be a BMS channel with $W\degle\BP(W)$. Then $\BP^k(W)\degle\BP^{k+1}(W)$ for all $k$, by Lemma~\ref{lem:R}(a), so
$W\degle\BP^k(W)\degle\BP^k(\Id)=M_k$, and reconstruction holds. Finitely supported channels $W$ with $W\degle\BP(W)$ up to
floating-point error, found from population dynamics, give reconstruction at $\kappa=0.995$, $0.95$, $0.72$ and $0.50$ for
$p_0=0.075$, $0.08$, $0.10$ and $0.12$. These are numerically stronger than the certificates of Table~\ref{tab:converse} at
those points, but they are not interval-certified.

\paragraph{The erasure comparison beyond $p_t$.}
Let $F_k(x)=\Cchi(\BP^k(\BEC_{1-x}))$ at $\kappa=1$. By~\eqref{eq:cor7}, (L1), (L2) and Lemma~\ref{lem:R}(a),
$\Cchi(\BP^k(P))\le F_k(\Cchi(P))$ for every BMS channel $P$, and $F_k$ is non-decreasing; so if $F_k(x)<x$ on $(0,1]$ for some $k$,
KS is tight at $p_0$ (the maps $F_k$ are also continuous, and Lemma~\ref{lem:R}(c) handles $\kappa<1$). The function
$F_1$ has a closed form. A floating-point evaluation on $441$ values of $x\in[10^{-4},1]$ shows $F_1(x)<x$ at these points for
$p_0\in\{0,0.004,\dots,0.060\}$, and bisection in $p_0$ places the last such value near $0.0611$. This is evidence only: there
is no control between grid points, below $x=10^{-4}$, or between values of $p_0$. With Theorem~\ref{thm:M1}, a certified
inequality $F_1(x)<x$ on the compact range $[\varepsilon(p_0),1]$ would suffice for tightness, and the evidence suggests that it
holds up to about $p_0=0.06$. We have not carried out this certification, which needs rigorous enclosures of the infinite
Poisson sums in $F_1$ on a fine grid of $x$; it is postponed, and we know of no obstruction to it.

\paragraph{The cubic term at $\ptc$.}
A center-manifold computation, in which the shape ratio $\E\theta^4/x^2$ is slaved to its relaxed value $K^*$ of
Section~\ref{sec:fine}, gives a one-step map $x\mapsto x+cx^2+ex^3$ at KS with
$e=2\lambda^2K^*-\kappa'/\lambda^2+3\lambda^2+\frac53$. This is a heuristic. It gives $e(\ptc)\approx+0.2077>0$, compared with the
rigorous upper coefficient $E_3(K^*,0)\approx0.417$ of Lemma~\ref{lem:fine}. If $e(\ptc)>0$, then for $p_0$ slightly below
$\ptc$ the truncated map has an unstable fixed point near $|c|/e$, which predicts reconstruction from exact leaves at KS, and
hence a failure of KS tightness, on an interval $(p^*,\ptc)$ with $p^*<\ptc$. Under the cubic heuristic, population
dynamics places $p^*$ in $[0.0725,\ptc)$; the numerics alone cannot separate $p^*$ from $\ptc$. This is compatible with Theorem~\ref{thm:M1}, which concerns only small leaf channels, and with the
numerical tricritical value $p_1=0.118(3)$ of~\cite{KMZ2014}, which corresponds to $p_0\approx0.0725$.

\paragraph{The majority estimator at KS.}
Iterating the recursion of Section~\ref{sec:parity} at $\alpha=\aKS(p_0)$ in floating point, the estimator reconstructs
exactly at KS for $p_0\ge0.120584$, where its error fixed point appears through a saddle-node bifurcation. This range is
contained in the range $(\ptc,\frac14)$ of Theorem~\ref{thm:R2}, which uses the lower envelope instead.

\subsection{Open problems}\label{sec:open}

\begin{enumerate}
\item \emph{KS tightness on $(0.0321,\ptc)$.} By Theorem~\ref{thm:M1}, tightness at $p_0<\ptc$ reduces to a finite
computation: a certified bound $\Cchi(M_k)\le\varepsilon(p_0)$ for one $k$, or a certified inequality $F_k(x)<x$ on the compact
range $x\in[\varepsilon(p_0),1]$. The local analysis near $x=0$ is no longer needed. A natural tool is the quantized
less-noisy upper bound on $\BP$ of~\cite[Algorithms~1--2, Proposition~19]{Gu2026}, adapted to the gauged kernel.
\item \emph{The true boundary.} Is KS tight on all of $[0,\ptc)$, or does tightness fail on some $(p^*,\ptc)$, as the cubic
heuristic suggests? A proof of failure needs a certified sub-fixed point or a lower envelope that sees the shape of the
messages; the envelope of Theorem~\ref{thm:L} is blind to it for $p_0\le\ptc$ (Remark~\ref{rem:envelope-silent}).
\item \emph{The point $\ptc$.} At $p_0=\ptc$ both robust reconstruction at KS and KS tightness are open. The second-order
coefficient vanishes there, and deciding either question would need a third-order analysis that tracks the shape ratio
$\E\theta^4/x^2$.
\item \emph{The threshold above $\ptc$.} Determine $\kappa_{\mathrm{rec}}(p_0)$ for $p_0>\ptc$, which Table~\ref{tab:converse}
brackets, and certify the floating-point sub-fixed points.
\item \emph{The random formula.} All results here concern the hypertree broadcast. Consequences of hypertree
reconstruction for random instances have been drawn for flip-symmetric models, such as the condensation threshold of random
NAE-SAT and hypergraph bicoloring~\cite[\S1.2]{Gu2026} and weak recovery in the hypergraph stochastic block
model~\cite{GuPandey2024}. For planted 3-SAT with the CDC planting, natural targets would be that for $0\le p_0\le0.0321$ the
planted assignment cannot be weakly recovered (that is, by an estimate $\hat x$ with $|\langle\hat x,x^*\rangle|$ at least a
positive constant times $n$) from the formula when $\alpha<\aKS(p_0)$, and that the
condensation threshold of the reweighted random 3-SAT model of~\cite{KMZ2014} whose planted version is~\eqref{eq:Q} equals
$\aKS(p_0)$, in analogy with~\cite[Theorem~2]{Gu2026}. Both are open.
\end{enumerate}

\appendix
\section{Computer-assisted verifications}\label{app:computer}

Three statements rest on finite computations in exact rational arithmetic: the twenty boxes of Theorem~\ref{thm:M1}, the
$38$ boxes of Corollary~\ref{cor:T}, and the certificates $T_4$ of Table~\ref{tab:converse}. Each program checks finitely
many inequalities between rational numbers; no floating-point number enters a decision. All programs are written in
Python with the standard \texttt{fractions} module, and each runs in a few seconds with less than $30$\,MB of memory. The
verification programs will be released publicly with a later version of this paper.

\paragraph{Interval arithmetic.}
A closed interval is stored as a pair of rationals, and after every operation the endpoints are rounded outward to the
dyadic grid $2^{-48}\Z$. On a box $I=[p_a,p_b]$ the program encloses $p_0\in I$ and $|\lambda|\in[(1-4p_b)/3,(1-4p_a)/3]$
independently, which is valid and only lossy, and evaluates every constant of Section~\ref{sec:critical} as an interval:
$\lambda^2$, $\kappa'=16p_0^2+2|\lambda|^3$, $a=8p_0^2/\lambda^2+|\lambda|$, $b'$, $C_D$, $c_2$ and $c_A$. Transcendental functions
are bounded by rational expressions:
\begin{itemize}
\item $e^z\le\sum_{k\le14}z^k/k!+3z^{15}/15!$ for $0\le z\le1$, with each term rounded up;
\item $\log(1/m)\ge\sum_{k<80}q^k/k$ with $q=1-m$ rounded down, for $0<m<1$;
\item $\log(1/z)\le k\log2+(r-1)$ with $1/z=2^kr$, $r\in[1,2)$, and $\log2\le0.6931472$.
\end{itemize}

\paragraph{The boxes of Theorem~\ref{thm:M1}.}
For each box of Table~\ref{tab:boxes} and its parameters $(\eta,\hat\delta,\Gamma)$, the program verifies, for every $p_0$ in
the box: (X) $c_2<\frac12$; $\hat\delta\le1/(3\eta)$; $\hat\mu=\mu(2\hat\delta)<1$; (E1) and (E2), with $\ell$ the certified lower
bound for $\log(1/\hat\mu)$ above and an upper bound for $\bar\tau$; and (Inv) at $\hat\varepsilon=2\hat\delta$. It returns a rational upper
bound for $E_3(\Gamma,\hat\varepsilon)$ over the box, whose value rounded up is $E_3^{\max}$ in Table~\ref{tab:boxes}. The remaining
hypotheses of Lemma~\ref{lem:box}, $\hat\delta\le\frac14$ and $E_3^{\max}>0$, can be read off the table. The parameters are found
by a search over a small rational grid; only the verification matters for the proof. A second, independently written
verifier, with its own interval class (outward rounding to $2^{-90}\Z$, the bound $e^z\le(1-z/n)^{-n}$ with $n=2^{20}$,
logarithm bounds from the series of $\operatorname{artanh}$ with an explicit tail, and each box split into eight
sub-boxes), confirms all hypotheses on all twenty boxes.

\paragraph{The boxes of Corollary~\ref{cor:T}.}
The interval $[0.0283,0.0321]$ is covered by the $38$ boxes $[0.0283+10^{-4}i,\,0.0284+10^{-4}i]$, $0\le i\le37$. On each box the
program searches $\eta\in\{\frac14,\frac12,\frac34\}$ and $\hat\delta\in\{0.030,0.032,\dots,0.078\}$, takes for $\Gamma$ the bound $\gamma_E$
of~\eqref{eq:E12} rounded up to a multiple of $\frac1{100}$, verifies the hypotheses of Lemma~\ref{lem:box} with the checker
above, and sets $\varepsilon_{\mathrm{box}}=\min(\hat\delta,\beta c_{\min}/(2E_3^{\max}))$ with $\beta=\frac{99}{100}$ and $c_{\min}=1-a_{\mathrm{hi}}$,
where $a_{\mathrm{hi}}$ is the upper endpoint of the enclosure of $a$. It then verifies $s_{\rho,\mathrm{hi}}<e'/3+e'^2/4$ with
$e'=\frac{999}{1000}\varepsilon_{\mathrm{box}}$ and $s_{\rho,\mathrm{hi}}$ the upper endpoint of the enclosure of $\rho-\frac32$. All $38$ boxes pass with
$\eta=\frac12$ and $\hat\delta=\varepsilon_{\mathrm{box}}=0.052$; the next box, $[0.0321,0.0322]$, fails the last inequality
($s_{\rho,\mathrm{hi}}=0.018230>0.017991$). The second verifier also confirms these boxes.

\paragraph{The certificates of Theorem~\ref{thm:R2}.}
Each entry $T_4$ of Table~\ref{tab:converse} is a pair of rationals $(x_0,t)$ for which the program checks, in exact
arithmetic at the rational value of $p_0$, that $\psi(x_0)\le\frac12$ and $q_4(2tx_0(1+ax_0))\ge x_0$. By Theorem~\ref{thm:R2}
this gives reconstruction for every $\kappa\ge t$. The pairs are listed in Table~\ref{tab:certs}; each can be checked with a
computer algebra system. The values of $t$ were found by bisection on a grid of $10^{-9}$, and $x_0$ by a search on a
rational grid; at $p_0=0.15$, $0.20$ and $0.24$ a finer search over $x_0$ gives the improved values shown.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
$p_0$ & $x_0$ & $t$ \\
\midrule
$147/2000$ & $4047/700984$ & $499977233/500000000$ \\
$37/500$ & $26531/2432632$ & $999833891/10^9$ \\
$3/40$ & $395884/18716625$ & $999364177/10^9$ \\
$2/25$ & $2859753/42313850$ & $992335703/10^9$ \\
$9/100$ & $13881483/96792400$ & $954566281/10^9$ \\
$1/10$ & $595197/3010775$ & $887595539/10^9$ \\
$3/25$ & $12999987/50000000$ & $27776013/40000000$ \\
$3/20$ & $226697/754378$ & $189822519/500000000$ \\
$1/5$ & $217033/680335$ & $67964901/10^9$ \\
$6/25$ & $295738/919153$ & $1969119/10^9$ \\
\bottomrule
\end{tabular}
\caption{The exact certificates behind the column $T_4$ of Table~\ref{tab:converse}: at each rational $p_0$,
$\psi(x_0)\le\frac12$ and $q_4(2tx_0(1+ax_0))\ge x_0$, so reconstruction holds for every $\kappa\ge t$.}
\label{tab:certs}
\end{table}

\paragraph{Identity checks.}
The identities of Lemmas~\ref{lem:C}, \ref{lem:K} and~\ref{lem:S} are proved in the text. As a check, a program verifies
them in exact arithmetic on finite sets of rational points, including the factorizations used in Lemma~\ref{lem:S}(iii) and
the clause formula of Lemma~\ref{lem:K}(iii) against brute-force enumeration of the gauged kernel; a second program verifies
them as polynomial identities in $(r_1,r_2,p_0)$ after clearing denominators. As an additional sanity check, which is not
part of any proof, the program \texttt{exact\_checks.py} compares, in exact rational arithmetic, the clause capacity of
Lemma~\ref{lem:C} and the one-step recursion of Lemma~\ref{lem:G} on a fixed tree of depth two (a root clause whose children
each have one clause with observed leaves) with direct enumeration of the ungauged model, at $p_0\in\{0,\frac1{40},\frac3{50},
\frac1{10},\frac15\}$.

\FloatBarrier

\end{document}